%% file: J413_Rev16_Manuscript.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,calc}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\title{Noisy Readout of a Signed Critical Ising Rotation:\\ Trial Complexity and Decoder Depth}
\ifdefined\AnonymousBuild
\author{}
\hypersetup{pdfauthor={}}
\else
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\
\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\hypersetup{pdfauthor={Lin Tao}}
\fi
\date{Public manuscript, Revision 16}

\begin{document}
\maketitle
\begin{abstract}
We study signed longitudinal rotations of size $cL^{-7/8}$ on one of two identical critical Ising ground states, using sitewise Bell readout. A known reference gives constant-trial discrimination with ideal labels, while a fixed, known, strictly positive invertible Bell-label noise channel raises the requisite number to order $L^{3/4}$ even with a constant-depth, bounded-range decoder. The decoder depth needed to restore a constant number of trials is $\Theta(\log L)$ even without extra initialized cells. The converse uses a finite-angle erasure bound on the full record and permits classical adaptation between trials. The construction uses almost pure local modes of the input to compute and repeat block swap parities with nearest-neighbor gates, without intermediate measurement or postselection.

We also study a separate single-copy local Fisher experiment with
binary detector noise before every within-trial feedback step and at final
readout. For fixed detector capacity, bounded-depth adaptive protocols
remain limited to order $L$ information compared with the noiseless
$L^{7/4}$. A layer-resolved light-cone argument gives a necessary
square-root-logarithmic depth. A reversible sweep and two stages of
noisy projective readout attain this order on the original spins alone.
Comparing the two noisy records cancels unknown prefix parities without
ancillas, resets, or feedback. For this same decoder, unflagged stochastic target flips in the first prefix sweep remove the enhanced Fisher fraction even if the full true prefix is reported. A known deterministic mask does not have this effect. We give separate sufficient vanishing and protection regimes, rather than a sharp crossover.
For shrinking first-sweep target-flip noise, the full record at the original bias loses
the critical Fisher fraction already when the corrected error times
\(L^3\) diverges. A separate formula tracks the enhanced full projection
labels through actual Ising amplitude ratios, while the accessible
parity has an explicit finite-fraction loss law.
Allowing a larger known operating bias without changing the decoder
gives a distinct sharp parity threshold: a constant Fisher fraction
survives exactly when the corrected fault probability is
\(O(L^{-1})\). The same bit yields a matching hard-budget test
for two local signs.

For the original two-copy Bell circuit at the small local bias \(L^{-2}\),
target-bit faults alone preserve the full critical Fisher order.
Adding fixed positive control-label noise instead makes even the
complete record's information vanish at this bias.
For vanishing control-label noise at the same bias, the exact
parity benchmark retains a nonzero fraction at
\(q=O(L^{-13/4})\), while a direct mixture estimate forces even
the complete Bell transcript to lose its fraction. A finite-chain
Majorana selection rule and a determinantal anti-concentration bound
give this loss whenever \(q L^3\sqrt{\log L}\to\infty\).
No matching full-record lower bound at that scale is asserted.
In fact the complete record loses the critical Fisher fraction
also at \(q=\kappa/(L^3\sqrt{\log L})\) for every fixed
\(\kappa>0\). Exact Bell signs and neutral arc ensembles, not
independent-label approximations, give the endpoint conclusion.
Collapse also holds at \(q=L^{-3}(\log L)^{-1/2}\exp[-(\log L)^{1/32}/2]\), with no matching achievability claim.
For a separate calibration diagnostic on the same two-copy circuit with clean target labels, a nonlinear Majorana balance test detects every odd control mask and a uniform positive fraction of every nonzero even mask; detection tends to one for growing weight. No affine linear syndrome with vanishing false rejection detects even masks. For a persistent unknown control mask, the full vector can instead be recovered with exactly order $\log L$ independent calibration shots at fixed block error: adjacent signed correlations attain it and a likelihood converse using the actual Fourier-projection law rules out fewer shots even for arbitrary full-record decoders. This separate static calibration result does not close the stochastic Fisher threshold.
\end{abstract}

\section{Experiment and results}
Let $L$ be even and let $\psi_L$ be the real, even ground state of
$H_{\rm I}=-\sum_{i=1}^{L} Z_iZ_{i+1}-\sum_{i=1}^{L}X_i$ on a periodic chain.
Write $M=\sum_i Z_i$ and $G=\sum_i G_i$, with $G_i=I\otimes Z_i/2$ on the two-spin site $i$. Each trial prepares independent rows $A$ and $B$ in $\psi_L$ and rotates row $B$ by $e^{-i\sigma\phi M/2}$, with unknown $\sigma\in\{-1,+1\}$ and known $\phi=cL^{-7/8}$. An optional common reference is $e^{-i\beta M/2}$ on row $B$. The original circuit then measures each opposed pair in the real standard Bell basis. A unitary decoder $D$ may act between the rotations and the Bell measurement, with disjoint gates in each layer and a fixed bound $r$ on gate diameter in cell units. Its worst-case depth cap is $h$, which may depend on $L$ but applies to every history. We consider both the data-only decoder and an enlarged resource allowing at most one initialized two-spin ancilla cell per original site, in the interleaving $D_1,A_1,D_2,A_2,\ldots,D_L,A_L$ with unused ancillas omitted. Here $D_i$ denotes a data cell, not a gate. Added cells are initialized independently of the sign and do not undergo the signal rotation. The decoder gates are ideal. There are no intermediate measurements, extra signal calls, noiseless side outputs or coherent quantum memory between trials. Choices of decoder and reference may use classical randomization and past records; the control policy is common to the signs.

In the noisy experiment a fixed $4\times4$ column-stochastic matrix $C$ maps the Bell labels to observed labels, independently across sites conditional on the entire ideal label vector. It is known, invertible, strictly positive entrywise, and independent of $L$. The same Bell measurement and confusion matrix act on every decoded output cell, including ancillas. We count fresh trials at fixed worst-sign error $1/4$.

\begin{theorem}[Original-circuit benchmarks]
There is $c_0>0$ such that, for every fixed $0<|c|\le c_0$, the original circuit ($D=I$) at $\beta=0$ has identical ideal and noisy full-record laws for the two signs. With ideal labels and a reference, the original circuit requires $\Theta(1)$ trials.
\end{theorem}

\begin{theorem}[Noisy records with shallow decoding]\label{thm:shallow}
At fixed $C,h,r$ and fixed $0<|c|\le c_0$, the noisy trial complexity is $\Theta(L^{3/4})$ for a decoder on the original cells, uniformly allowing decoder and reference choices based on earlier trials. The upper bound uses $D=I$.
\end{theorem}

\begin{theorem}[Depth for a constant trial budget]\label{thm:depth}
At fixed $C,r$ and fixed $0<|c|\le c_0$, a bounded number of noisy trials requires depth $\Omega(\log L)$ even with at most one initialized, noisy-output ancilla cell per original site. Depth $O(\log L)$ suffices using only the original data cells and nearest-neighbor gates. An alternative construction with one initialized noisy-output ancilla cell per site attains the same order. Thus the optimal depth order is $\Theta(\log L)$ with or without the allowed added cells.
\end{theorem}
In the original zero-reference circuit, complex conjugation interchanges the signs and leaves both the initial state and every Bell projector real. Thus it preserves the ideal full-vector law, and stochastic processing preserves equality. This is not an alias for arbitrary decoders at nominal $\beta=0$: the decoder itself can implement a known on-site reference.

\section{Full-record converse at variable decoder depth}
Let $U$ have all entries $1/4$. Choose $0<\eta<\min(1,4\min_{a,b}C_{ab})$ and write $C=\eta U+(1-\eta)R$ with $R$ column-stochastic. A more informative experiment independently erases each two-spin output cell, including any ancilla, with probability $\eta$ \emph{after} decoding, saving the pattern as a flag and retaining the quantum systems at the other sites. The target law is obtained by Bell measurement and $R$ on retained sites and by independent uniform labels on erased sites, then discarding the flag. Tracing out erased sites produces exactly the retained ideal marginal even for entangled decoded systems.

Fix one common decoder and one reference. Extend each $G_x$ by the identity on added cells. Let $\xi$ be the decoded zero-signed-angle input with the chosen reference and initialization. A mixed initialization can be purified by an auxiliary system that is traced out and on which all subsequent operations are the identity. The decoded vector path is
\[
 \psi_t=e^{-itH}\xi,\qquad H=DGD^\dagger=\sum_x H_x,\qquad
 H_x=DG_xD^\dagger .
\]
These are the exact decoded states for $t=\pm\phi$ and their continuous interpolation. Each $H_x$ has norm $1/2$ and support in the ball $S_x$ of radius $rh$ about $x$, because each layer expands its support by at most $r$. Thus $|S_x|\le s=2rh+1$, and for each data center $x$ at most $v=4rh+1$ data centers $y$ have $S_x\cap S_y\ne\varnothing$, even when a light cone wraps around the ring or not every ancilla is used.

For an erasure pattern $E$ put
\[
 a_x(E)=\eta^{-|S_x|}{\bf1}_{S_x\subseteq E},\qquad
 K_E=\sum_x a_x(E)H_x.
\]
The gauge $e^{itK_E}$ acts only on the environment, because all summands with nonzero weight are supported on erased systems. Let $J_E$ be the fixed isometric routing of retained and erased systems to the receiver and environment, respectively. Use orthogonal copies of the pattern flag in both subsystems. A purification of the flagged receiver output is
\[
 |\Psi_t\rangle=\sum_E\sqrt{\Pr(E)}\,|E\rangle_{\rm rec}|E\rangle_{\rm env}
           \otimes J_E e^{itK_E}e^{-itH}\xi .
\]
The gauge does not change the conditional receiver state, and the environment's flag makes its mixture over patterns exact. The derivative in each branch is $iJ_E e^{itK_E}(K_E-H)e^{-itH}\xi$. This uses only commutation of each generator with its own exponential and would not require the local terms to commute, though these particular conjugated terms do.

Independence of the erasure mask gives the exact identities
\[
 \E a_x=1,\qquad
 \E[(a_x-1)(a_y-1)]
   =\eta^{-|S_x\cap S_y|}-1 .
\]
The covariance vanishes for disjoint supports. Orthogonality of the pattern flags now gives the uniform speed bound
\begin{align*}
 \|\dot\Psi_t\|^2
 &=\langle\psi_t,\E[(K_E-H)^2]\psi_t\rangle\\
 &=\sum_{x,y}(\eta^{-|S_x\cap S_y|}-1)
                 \langle\psi_t,H_xH_y\psi_t\rangle
 \le C_* L,\qquad
 C_*=\tfrac14 v(\eta^{-s}-1).
\end{align*}
Here $C_*=C_*(h)$. The bound uses the norm product for each overlapping pair, and its derivation also applies when $h$ grows. The mask calculation does not use any independence of the quantum sites.

For classical probability laws $p_+,p_-$, define the affinity
$\mathcal A(p_+,p_-)=\sum_b\sqrt{p_+(b)p_-(b)}$.
The actual noisy measurement is a parameter-independent measurement of the purification, with the appropriate registers ignored. By Cauchy--Schwarz applied to each outcome of its pulled-back POVM, the affinity is at least $|\langle\Psi_{-\phi},\Psi_\phi\rangle|$. Integration over the entire endpoint interval gives
\[
 1-\mathcal A(p_+,p_-)
 \le \tfrac12\|\Psi_\phi-\Psi_{-\phi}\|^2
 \le 2 C_* L\phi^2 .
\]
This is a finite-endpoint bound, not an inference from the Fisher information at one angle.

Pre-sample the protocol's classical random seed, independently of the sign and physical preparations, and reveal it in the transcript for the converse. At any common fixed seed and past record the policy selects the same controls under both hypotheses. A seed can encode every randomized choice, including conditional ones. There is no conditioning on a sign-dependent distribution of choices without keeping the past record. The uniform bound above applies to the new conditional record. For $\epsilon_L=2C_* L\phi^2<1$, expanding the affinity by prefix and next outcome gives
\[
 \mathcal A_n\ge (1-\epsilon_L)^n,\qquad
 1-\mathcal A_n\le n\epsilon_L
\]
for every seed, and hence also when averaged with the common seed law. The deficit inequality is trivial if $\epsilon_L\ge1$. Ignoring the seed cannot lower affinity. Any test with both errors at most $1/4$ requires total variation at least $1/2$. Since $\mathrm{TV}^2\le 2(1-\mathcal A_n)$, it requires
\[
 n\ge (16C_*(h)L\phi^2)^{-1}.
\]
This gives $\Omega(L^{3/4})$ for fixed $h,r$. More generally, for fixed $r\ge1$ there are constants $a_1,a_2>0$, independent of $L,h$ and the control policy, such that
\[
 n\ge \frac{a_1 L^{3/4}}{(1+h)\exp(a_2 h)}.
\]
A bounded trial budget therefore gives $a_2 h+\log(1+h)\ge \tfrac34\log L-O(1)$, implying $h=\Omega(\log L)$. This proves both converse claims, including the lower bound for any allowed use of at most one added cell per site.

\section{Calibrated score and matching upper bound}
Let $x$ list the Bell eigensigns of $X^A X^B$ and choose the real scores $w$ by $C^\top w=x$. Conditional on the entire ideal vector, the observed score sum has mean equal to the ideal eigensign sum, and its conditional variance is at most $K_C L$ by conditional independence. Thus its mean is exactly the ideal mean and its variance differs from the ideal variance by at most $K_C L$.

Choose $\beta=\pi/2$. Setting $t=\pi/2+\sigma\phi$, conjugation on row $B$ gives the score observable
\[
S_t=\cos t\sum_i X_i^A X_i^B-\sin t\sum_i X_i^A Y_i^B .
\]
The real ground state has $\langle Y_i\rangle=0$. Its transverse magnetization is
\[
m_X=\frac1L\sum_{k=(2j+1)\pi/L}|\sin(k/2)|
    =\frac1{L\sin(\pi/(2L))}\ge\frac2\pi .
\]
Indeed the even Jordan--Wigner sector has antiperiodic momenta and the ground energy at transverse field $g$ is
$-\sum_k\sqrt{1+g^2-2g\cos k}$; differentiating at $g=1$ and summing gives the formula. Thus $\E S_t=-\sigma Lm_X^2\sin\phi$.

To bound the variance let $Q=H_{\rm I}-E_0$ and $A_f=\sum_i f_iZ_i$ for real $f_i$. Set $B_f=i[H_{\rm I},A_f]=\pm 2\sum_i f_iY_i$ and $m_j(f)=\langle A_f Q^j A_f\rangle$. Then $m_1(f)=\tfrac12\langle[A_f,[H_{\rm I},A_f]]\rangle$ and
$m_3(f)=\langle B_f Q B_f\rangle=\tfrac12\langle[B_f,[H_{\rm I},B_f]]\rangle$.
Both are at most $K\|f\|_2^2$ by bounded-range, uniformly bounded commutators, using $2|f_i f_j|\le f_i^2+f_j^2$. The spectral Cauchy--Schwarz inequality gives $m_2(f)\le\sqrt{m_1(f)m_3(f)}$; also $m_2(f)=\|B_f\psi_L\|^2$. Therefore the real positive semidefinite matrix $C_Y(i,j)=\langle Y_iY_j\rangle$ has uniformly bounded operator norm. The matrix $C_X(i,j)=\langle X_iX_j\rangle$ is positive semidefinite with trace $L$. Because the two prepared rows are independent, the variance of $\sum_i X_i^A Y_i^B$ is $\operatorname{tr}(C_X C_Y)=O(L)$, with no independence assumption within a row. The other sum in $S_t$ has variance at most $L^2$, but $|\cos t|=O(|\phi|)$. Cauchy--Schwarz for the cross term gives $\operatorname{Var}(S_t)=O(L)$ since $\phi^2L^2=O(L^{1/4})$. Assigning the sign estimate as $-\operatorname{sgn}(\sin\phi)\operatorname{sgn}(\overline S)$ (with either choice on a tie) consequently succeeds after $O((L\phi^2)^{-1})$ trials by Chebyshev's inequality.

\section{Noiseless separation and finite-ring magnetization}
Take $\beta=\phi$. The two total angles on row $B$ are $0$ and $2\phi$. The product of per-pair swap signs is the full two-row swap, diagonal in the observed ideal Bell basis. The two expectations are $1$ and $|\langle e^{-i\phi M}\rangle|^2$, respectively, by the swap identity for product vectors. A uniform positive gap in these expectations gives a constant-trial test.

Here $\langle M^2\rangle\asymp L^{7/4}$. For detail, the even-sector Jordan--Wigner contraction at criticality is obtained by summing the symbol $-i e^{ik/2}$ over antiperiodic momenta $0<k<2\pi$; the finite geometric series has absolute scale $[L|\sin(\pi(d+1/2)/L)|]^{-1}$ at integer displacement $d$. The spin string and Wick's rule give, up to signs that drop out of the absolute determinant,
\[
\langle Z_i Z_{i+r}\rangle
=\left|\det_{1\le a,b\le r}\left[\frac{1}{L\sin(\pi(a-b+1/2)/L)}\right]\right|
\quad(1\le r\le L/2).
\]
Use the trigonometric Cauchy determinant: each sine at difference $j$ in the numerator has exponent $2(r-j)$, and the denominator contains the pairs at $j\pm 1/2$ to power $r-j$ and the factor at $1/2$ to power $r$, besides the overall $L$ normalization. Write $h_L(x)=\log[\sin(\pi x/L)/(\pi x/L)]$. Comparing with the corresponding infinite Cauchy determinant $D_r$ replaces the logarithm of the ratio by $-rh_L(1/2)$ plus
$\sum_{j=1}^{r-1}(r-j)[2h_L(j)-h_L(j+1/2)-h_L(j-1/2)]$.
Evenness and the bound $|h_L''|\lesssim L^{-2}$ on this range make the ratio uniformly bounded above and below. The ordinary Cauchy determinant gives
$D_{r+1}/D_r=(2/\pi)\prod_{j=1}^{r}(1-1/(4j^2))^{-1}=\prod_{j>r}(1-1/(4j^2))$
by the Euler sine product. Its logarithm is $-1/(4r)+O(r^{-2})$, so $D_r\asymp r^{-1/4}$. Summing the finite-ring correlations and using reflection $r\leftrightarrow L-r$ proves the claimed second-moment order.

The fourth moment satisfies $\langle M^4\rangle\le 3\langle M^2\rangle^2$. At finite inverse temperature the Trotter representation in the $Z$ basis is a zero-field ferromagnetic classical Ising cylinder. The four-point Lebowitz inequality \cite{lebowitz} compares each four-spin moment to the sum of the three paired two-point products. Sum over four sites at equal Trotter time, then take the Trotter limit and the fixed-$L$ ground limit. Spin-flip symmetry makes $\chi=\langle e^{-i\phi M}\rangle$ real. The cosine bounds give
\[
\tfrac12\phi^2\langle M^2\rangle-\tfrac1{24}\phi^4\langle M^4\rangle
\le 1-\chi\le \tfrac12\phi^2\langle M^2\rangle .
\]
For sufficiently small fixed $0<|c|\le c_0$, the lower bound is a strictly positive constant in $L$ and the upper bound ensures $\chi>0$. Thus $1-\chi^2$ is uniformly positive. Under the zero-angle hypothesis the swap sign is always positive; otherwise a negative sign has uniformly positive probability and repeated trials suffice.

\section{Logarithmic-depth construction with noisy-output ancillas}

Use exactly one added cell per data cell. Choose two distinct Bell labels $b_0,b_1$ and use their Bell vectors as the virtual $\lvert0\rangle,\lvert1\rangle$ basis on every ancilla, initialized in $\lvert0\rangle$. The data bit $z_i$ is the singlet indicator of the data Bell label, so the pair-swap sign is $(-1)^{z_i}$. There is no assumption that the data Bell basis factors into a parity bit and a second bit: the triplet has dimension three. Instead use, in parallel for adjacent $D_i,A_i$, the controlled unitary
\[
 U_i=(I-\Pi_{\rm singlet}^{D_i})\otimes I+
             \Pi_{\rm singlet}^{D_i}\otimes X^{(01)},
\]
where $X^{(01)}$ interchanges the chosen two ancilla Bell vectors and is identity on their orthogonal complement. On each data Bell basis vector this copies its singlet indicator to the initialized ancilla without changing the data label.

Partition the $L$ data cells into contiguous blocks of lengths $q$ between $\ell$ and $2\ell-1$ with $\ell=\lceil a\log L\rceil$, using a constant $a$ chosen below. For sufficiently large $L$, use blocks of length $\ell$ and merge any nonempty shorter remainder with the preceding block. All blocks run in parallel. Within a block index the ancillas locally from $1$ to $q$. After the gates $U_i$, perform the following unitary schedule:
\begin{enumerate}
\item In increasing order $i=1,\ldots,q-1$, apply the virtual CNOT $A_i\to A_{i+1}$. Each ancilla holds a prefix parity, and $A_q$ holds the full block parity $P$.
\item Undo all these CNOTs except the last, in order $i=q-2,\ldots,1$. This restores $A_1,\ldots,A_{q-1}$ to their local singlet indicators and leaves $A_q$ at $P$. Reapply $U_i$ in parallel on the first $q-1$ cells to clear those ancillas to $\lvert0\rangle$.
\item In decreasing order $i=q,\ldots,2$, use the virtual CNOT $A_i\to A_{i-1}$ to copy $P$ to all cleared ancillas.
\end{enumerate}
Extend each virtual CNOT by identity off its two-cell logical subspace. Neighboring ancillas $A_i,A_{i+1}$ have the intervening data cell $D_{i+1}$. Swapping $A_i$ with that cell, applying the appropriate adjacent CNOT, and swapping back implements the desired gate exactly and acts as identity on the intervening data factor. Each step costs at most three nearest-neighbor two-cell gates, so the block depth is at most $2+3[(q-1)+(q-2)+(q-1)]\le9q$ for $q\ge2$. Thus the decoder has depth $O(\log L)$ and uses no intermediate measurement or reset.

On each complete original data Bell basis vector the circuit leaves all data labels unchanged and writes its block parities in the ancillas. By linearity, the joint final ideal Bell distribution is exactly that of sampling the original ideal data labels and appending their encoded parities. This describes the distribution only; the protocol never observes an ideal intermediate Bell label. Conditional on any such original ideal vector, the noisy labels on the $q$ ancillas of a block have law $p_P^{\otimes q}$, where $p_j=C_{\cdot b_j}$. The ideal vector may have arbitrary correlations.

The two columns are distinct, so $\zeta=\sum_y\sqrt{p_0(y)p_1(y)}<1$. Decide each block parity by maximum likelihood between $p_0^{\otimes q}$ and $p_1^{\otimes q}$. Under either parity the error is at most $\zeta^q$: on a decision-error set, the true likelihood is bounded by the geometric mean of the two likelihoods. Take $a>2/|\log\zeta|$. Conditional on any ideal data vector, the probability that any block is decoded wrongly is at most $L\zeta^\ell=o(1)$. Multiplying the estimated block parity signs gives a statistic $\widehat W\in\{-1,1\}$ whose mean differs by $o(1)$ from that of the original noiseless full swap $W$, uniformly for both hypotheses.

Use the common reference $\beta=\phi$. The noiseless benchmark above gives $\mathbb E W=1$ at angle zero and $\mathbb E W\le1-\Delta_c$ at angle $2\phi$ for some constant $\Delta_c>0$. The recovered statistic therefore retains a positive uniform gap. For all sufficiently large $L$, threshold its empirical mean at $1-\Delta_c/2$; a fixed number of fresh trials depending on $\Delta_c$ makes both errors at most $1/4$. All trials are kept. The original noisy data labels may be ignored, but neither data nor ancilla provides a noiseless output. This proves the asserted alternative upper bound with added cells.

\section{Logarithmic depth on the data cells alone}\label{sec:dataonly}

We now supply the clean parity registers using the original data. The needed input property is a linear number of modes per block with exponentially small minority occupation probability. We prove it directly on the finite critical ring.

\paragraph{Block modes with exponentially small minority.}
Use the even-parity Jordan--Wigner representation of the chain in the experiment. Orient the Majoranas as two species per site. The off-species covariance $U$ on the full ring is real and orthogonal; the same-species blocks vanish. Up to harmless signs or transposition, the critical multiplier is $i\,\operatorname{sgn}(k)e^{ik/2}$ at the antiperiodic momenta and
\[
 U_{ij}=-\frac1{L\sin(\pi(i-j+1/2)/L)} .
\]
Indeed, pairing opposite modes at $x=2\pi(i-j+1/2)/L$ uses
\[
 \sum_{a=0}^{L/2-1}\sin((a+1/2)x)=\frac{\sin^2(Lx/4)}{\sin(x/2)}.
\]
The numerator is $1/2$ for this argument. Orthogonality follows from the unit modulus of the Fourier multiplier. This is the same critical covariance as in the finite-ring check of the noiseless benchmark. The spin restriction to a contiguous block is represented by the block-local Majoranas with this restricted covariance: the exterior Jordan--Wigner string cancels on even monomials and odd moments vanish in the globally even state. The ring cut can also be chosen at the start of the block. In either description the block state obeys the Gaussian Wick rule.

Let $I$ consist of $\ell$ consecutive sites and $J$ be its complement, with $L\ge4\ell$. Set $X=U_{IJ}$. Preserve the outer quarter of the block rows exactly, costing rank at most $\ell/4+O(1)$. For each complement column, expand the remaining entries as a function of the centered complex row coordinate $z$. Its poles are at the column's half-shifted positions, repeated modulo $L$. Write $D_j$ for their minimum distance from the block center, so $D_j\ge\ell/2-O(1)$. On $|z|=7\ell/16$, the function is analytic and has modulus at most $C_1/D_j$: the real circular distance to a pole is at least $D_j-7\ell/16\ge c_1 D_j$, and $|\sin(u+iv)|\ge|\sin u|$. The retained rows satisfy $|z|\le3\ell/8+O(1)$. Truncating each Taylor series after degree $\lfloor\ell/8\rfloor$ has rank at most $\lfloor\ell/8\rfloor+1$ on these rows, with entrywise error at most $C_2 D_j^{-1}\exp(-a_0\ell)$ by Cauchy's estimate and the fixed radius ratio. Since $\sum_{j\in J}D_j^{-2}\le C_3/\ell$, the Frobenius norm of the remainder is at most $C_4 e^{-a_0\ell}$. The total approximant has rank at most $3\ell/8+O(1)<\lfloor\ell/2\rfloor$ for large $\ell$. Hence $\sigma_{\lfloor\ell/2\rfloor+1}(X)\le C_4 e^{-a_0\ell}$.

The identity $U_{II}U_{II}^{\mathsf T}=I_\ell-XX^{\mathsf T}$ supplies at least $\lfloor\ell/2\rfloor$ singular values of $U_{II}$ within $O(e^{-2a_0\ell})$ of one. In the block Gaussian normal form the corresponding mode probabilities are $(1\pm \nu_j)/2$, where $\nu_j$ is the singular value. Thus each selected mode has exponentially small minority probability, without assuming independence of different physical blocks.

\paragraph{Compression in linear block depth.}
Choose an $SO(2\ell)$ Majorana diagonalizer of the block covariance. A determinant-minus-one normalizer can be corrected by flipping one axis and retaining the corresponding signed canonical block. The diagonalizer has a linear-depth implementation: for an $n\times n$ orthogonal matrix, eliminate entry $(i,j)$, $i>j$, by an adjacent-row plane rotation on rows $i-1,i$ at layer $2j+n-i$. Lower eliminations in a column and the previous-column eliminations of its two participating rows occur first. Pairs sharing the layer have row indices separated by at least two; the depth is at most $2n$. The residual even-parity diagonal signs are obtained by adjacent two-axis $\pi$ flips, using the prefix parities of the desired negative signs to select the bonds, and two colors to schedule those bonds. Inverting the factorization gives the desired diagonalizer. Adjacent Majorana rotations act within one spin site or between neighboring sites in the block's Jordan--Wigner order, with at most a constant extra coloring for Majorana pairs meeting the same spin. Thus the block compression is a nearest-neighbor spin circuit of depth $O(\ell)$ \cite{jiang}.

Apply the same compression to both rows of a block and, if necessary, the same occupation flips on the selected modes of both rows to make their known majority value zero. This tensor-square operation commutes with the block row swap, so all blocks together preserve the original global swap $W$. At total angle zero, the probability that any selected paired position in the block differs from $00$ is at most $C_5\ell e^{-a_1\ell}$ for some $a_1>0$, by the occupation union bound in the two rows.

\paragraph{Control of leakage for the actual rotations.}
Use the matched common reference $\beta=\phi$, giving total angles $t=0$ and $2\phi$ on the second row. Partition into blocks of lengths $\ell_m\in[b,2b]$, $b=\lceil A\log L\rceil$, merging a final short remainder. Let $P_m$ project, after compression, onto all selected pairs being $00$ in block $m$. To compare to angle zero in the uncompressed block, conjugate $P_m$ back by the fixed compression. Only the rotation on the block acts on its reduced state; the local row generator has norm $\le\ell_m/2$. Acting on a purification, the rotated dirty-projection norm is at most its unrotated norm plus $\|e^{-itG_m}-I\|\le |t|\ell_m/2$. Squaring gives
\[
 \Pr_t(1-P_m)\le 2\Pr_0(1-P_m)+C_6\phi^2\ell_m^2 .
\]
The commuting projectors give total leakage, for $P=\prod_m P_m$,
\[
 \Pr_t(1-P)\le C_7 L e^{-a_1 b}+C_8 bL^{-3/4}=o(1)
\]
for sufficiently large $A$. This does not sum a first-order trace-distance bound over blocks. The compressed true state can be compared to its normalized $P$-projected state with trace distance at most the square root of this leakage, since the squared overlap is $\Pr_t(P)$. The projectors also commute with $W$. The projection is only for the estimate: the actual protocol performs no test, rejection, or postselection.

\paragraph{Parity and repetition using the selected data pairs.}
On the projected subspace the selected $00$ pairs are genuine tensor factors, even if the active pairs are correlated across blocks. Each selected pair has local swap sign $+1$, so the swap parity in that block comes from the active pairs alone. Choose one selected pair as accumulator. The following block routing acts on the original cells with adjacent two-cell gates.
\begin{enumerate}
\item Move the accumulator token to the left edge by adjacent SWAPs. In a left-to-right sweep, if the next token is active, use its singlet projector to control a flip on the first bit of the accumulator, as in the controlled unitary of the preceding section. Skip selected clean tokens. After each encounter advance the accumulator by a SWAP, then reverse the sweep routing and the initial routing using SWAPs only. This restores the original token locations. The accumulator now holds the block parity as $00$ or $10$; the active pair labels are unchanged.
\item Route the accumulator to the left edge again and sweep over the original token order. On encountering another selected clean token, CNOT from the accumulator's first bit into that token's first bit, initially zero. Skip the active pairs. Reverse the routing, without CNOTs, to return every token to its original cell. All selected pairs now contain the same parity in their first bit. Apply to each selected pair a local unitary mapping $00,10$ to the chosen Bell vectors $b_0,b_1$.
\end{enumerate}
Token positions and selected sets are fixed by the circuit; no branch is decided from an intermediate measurement. Each sweep has linear depth and both gates in the sweep are constant-size cell primitives. Process the blocks in parallel. For each joint block-parity sector of the active pairs, the selected tokens end in the corresponding repeated Bell labels. Distinct sectors produce orthogonal token-label supports, so a final ideal Bell measurement has exactly the parity-sector probabilities, followed by the label kernel. No Bell label outside the final measurement is observed.

On the projected state, apply the same classical likelihood test to the selected tokens of each block. There are at least $\lfloor\ell_m/2\rfloor-1$ usable labels even if the accumulator is ignored. With $\zeta<1$ as above, their conditional parity errors are at most $\zeta^{\lfloor\ell_m/2\rfloor-1}$. The union bound tends to zero for sufficiently large fixed $A$. Contractivity of trace distance for both the noisy decoded record and the ideal swap statistic transfers this conclusion to the actual unprojected state. Thus the estimated global swap mean differs from the original noiseless mean by $o(1)$ under either sign. The noiseless contrast $\Delta_c>0$ then gives $O(1)$ fresh trials exactly as before. All original cells are measured through the same noisy channel. With the converse, this proves Theorem~\ref{thm:depth} on the original cells.

\section{Scope and relation to prior work}
Related two-copy Bell measurements and commanded single-row phases appear in Bluvstein et al.\ \cite{bluvstein}; they do not certify the critical preparation, the stipulated classical confusion matrix, or this exponent in a device. Lamacraft and Fendley \cite{lf} study the critical order-parameter distribution. Our channel argument uses the purification and environment-gauge freedom of noisy quantum metrology \cite[Eqs.~(9)--(13)]{dd}. The conjugated generator need not factor into single-site parameter channels, so the direct step here is the cancellation of mask covariances for disjoint supports and the resulting finite-angle bound for the complete Bell record. Faist et al.\ \cite[Secs.~V.C, VII.E--F and VIII]{faist} study complementary-channel sensitivity, single located erasure and many-body damping. Zhang et al.\ \cite{zhang} use shallow variational decoding to distinguish Ising-code behavior under specified predecoder dephasing at finite sizes. Neither comparison uses this fixed, postdecoder classical label-noise model and signed-rotation test. Initialized-ancilla repetition for active readout is known \cite{hicks,gunther,exponential}. In particular, Huang \cite{exponential} also studies parity-sensitive readout, by protecting individual raw bits. Here we coherently compute block swap parities before repetition to stay within one extra cell per site and prove a matching depth converse for all bounded-range decoders in that resource. Neither the repetition code nor active readout is a novelty claim.

The data-only construction uses the finite-ring free-fermion block covariance, not a universal critical-chain assumption. Finite-chain entanglement spectra and structured low-rank estimates have independent precedents \cite{eisler,beckermann}; we use an explicit finite-ring Taylor estimate to obtain sufficient almost pure modes and control their actual signed-rotation leakage. Linear-depth local Gaussian circuits are known \cite{jiang}. The results concern one fixed one-dimensional model and a fixed label matrix. They give the trial order for constant depth and the depth order for constant trials on the original cells. They do not establish a full tradeoff for intermediate depth and trial budgets, longer-range gates, gate faults, coherent cross-trial controls, arbitrary CFTs, or correlated or $L$-dependent label noise. Strict positivity is used in the converse; invertibility is used by the calibrated score and guarantees distinct columns for the block decoder. No sharp prefactor, device calibration, or general priority claim is made.

\section{A separate adaptive experiment: binary noise before feedback}

Let \(a=2p\in(0,1)\) and let \(b\) be the per-site, per-layer bit cap.
For the complete single-copy record, uniformly in the angle and all
allowed protocols, the following bound holds whenever \(L>4D\),
\(D\ge1\). \[
 F\le \min\left\{F_Q,\ L a^{-b(D^2+2D)}
       \left(1+4D a^{bD}\right)\right\}. \tag{Adapt.1}
\] An all-size overlap formula is given below. In particular
\(F\le C L\exp(CD^2)\) with constants depending only on \(p,b\). A fixed
positive fraction of the noiseless information requires \[
 \liminf_{L\to\infty}\frac{D}{\sqrt{\log L}}
 \ \ge\ \sqrt{\frac{3}{4b\log(1/(2p))}} . \tag{Adapt.2}
\] The coefficient reflects the exact layer-by-layer counting of
detector slots. The coefficient in this lower bound is not asserted to be optimal.

\subsubsection{Experiment and permitted
resources}\label{ad-experiment-and-permitted-resources}

Take even \(L\ge4\), lattice distance on the cycle, and \[
 H=-\sum_j (Z_jZ_{j+1}+X_j),\quad
 M=\sum_j Z_j,\quad G=M/2,\quad \psi_\theta=e^{-i\theta G}\psi ,
\] with \(\psi\) the unique ground vector. We estimate the angle at
zero, obtaining an upper bound at every angle. The parameter enters only
once. The controller has no oracle for it.

Each site starts with the spin and fixed local product ancillas. There
are \(D\) elapsed layers including waiting, intermediate instruments,
resets and final detection. Parallel operations use disjoint wires, each
operation on one site or a nearest-neighbor pair with bounded arity. A
classical message can traverse at most one bond per layer. Only
previously available corrupted reports and independent random seeds
select operations. Measurements can leave arbitrary local quantum
outputs, including a state that stores the raw result. Subsequent access
through a detector costs a fresh noisy slot. A noiseless classical raw
record, an error flag, or raw-dependent timing accessible to the
controller or analyst is excluded.

At most \(b\) binary detector outputs originate at any site per layer,
including terminal bits. Assign each output to a site in its
operation\textquotesingle s support. Reserve the full deterministic
array of \(bLD\) slots. Unused slots carry dummy raw zeros passed
through the same independent binary symmetric channels (BSCs), ignored
by controls. Such padding is mathematical bookkeeping. Revealing the
padded transcript and independent control seeds only increases available
information. Actual reports, schedule, messages, stopping decisions and
final processing are then recoverable. Fix the seeds for the proof. All
estimates are uniform in them.

A gate with \(k\) bits is an instrument of completely positive maps
\(\mathcal I_x\), \(x\in\{0,1\}^k\), with trace-preserving sum. For each
bit \(x\), the same corrupted report \(y\) reaches the controller and
the transcript. Reports can subsequently be copied faithfully. Classical
processing after the experiment is unrestricted. The resource counted is
total elapsed depth, not just the number of entangling layers. No Bell
pairs or other ancillary entanglement are assumed.

\subsubsection{Reconstructing the endogenous
likelihood}\label{ad-reconstructing-the-endogenous-likelihood}

For one slot write \[
 B(y|x)=(1-a)\mathbf1_{y=x}+a/2,\qquad
 B_0(y|x)=\mathbf1_{y=x},\quad B_1(y|x)=1/2.
\] Choose an independent Bernoulli(\(a\)) array \(f\) over reserved
slots before the experiment. It indexes a mathematical mixture and is
unavailable during feedback. Let \(h_t\) be the history available to the
controls of layer \(t\) as determined by the reported prefix. Let
\(\mathcal I^{t,h_t}_{x_t}\) be the product layer instrument with raw
vector \(x_t\). For a fixed reported vector \(y_t\) define \[
 \mathcal K^{t,h_t}_{f_t,y_t}=
 \sum_{x_t}\prod_{s\text{ in layer }t} B_{f_s}(y_s|x_s)
                   \mathcal I^{t,h_t}_{x_t}.
\] Composition, including all quantum output wires, gives \[
 P_f(y)=\mathrm{Tr}\,
 \mathcal K^{D,h_D}_{f_D,y_D}\cdots
 \mathcal K^{1,h_1}_{f_1,y_1}(\rho_\theta\otimes\sigma),
 \quad P(y)=\sum_f\pi(f)P_f(y),\qquad
 \pi(f)=a^{|f|}(1-a)^{bLD-|f|}.
\] Here \(|f|\) counts ones,
\(\rho_\theta=|\psi_\theta\rangle\langle\psi_\theta|\), and \(\sigma\)
is the initial ancillary state. To see the equality, hold the
\textbf{reported} path fixed while expanding the product of BSC factors.
Every summand uses the controls of that same path. The distribution of
later raw outcomes can depend on earlier reports. Applying a BSC to an
entire precomputed clean trajectory would generally give the wrong
likelihood.

For every fixed \(f\) and every reached prefix, summing the next
reported vector gives a trace-preserving channel. Summing the tree from
the leaves proves that the input effects \(E_{f,y}\) satisfy
\(\sum_y E_{f,y}=I\), \(P_f(y)=\mathrm{Tr}(E_{f,y}\rho_\theta)\). There
is no posterior normalization in this effect.

Writing dots for angle derivatives, weighted Cauchy--Schwarz gives \[
 \frac{(\sum_f\pi(f)\dot P_f(y))^2}{P(y)}
 \le \sum_{f:P_f(y)>0}\pi(f)\frac{\dot P_f(y)^2}{P_f(y)}. \tag{Adapt.3}
\] At a zero of a conditional probability its derivative vanishes by
nonnegativity and differentiability. Every padded \(y\) has positive
physical probability by the all-replacement branch. Equivalently the
observed score is a posterior average of flag-resolved scores. The
posterior \(\pi(f)P_f(y)/P(y)\) need not factorize. Only \textbf{after
summing} (Adapt.3) over \(y\) will we average complete conditional
information bounds with the independent prior \(\pi\).

\subsubsection{Backward effects and simultaneous
cancellation}\label{ad-backward-effects-and-simultaneous-cancellation}

For input site \(j\) use the deterministic set \[
 T_j=\{(i,t,k):1\le t\le D,\ d_L(i,j)\le t,\ 1\le k\le b\}.
\] These are the slots whose possible backward influence regions contain
\(j\). Set \(A_j=\{f_s=1\ \forall s\in T_j\}\) and \(q_j=a^{|T_j|}\). We
claim \[
 f\in A_j\quad\Longrightarrow\quad E_{f,y}=I_j\otimes E^{\bar j}_{f,y}
 \quad\text{for every }y. \tag{Adapt.4}
\]

Start at the output with identity. Assume the backward effect after
layer \(t\) is identity on \textbf{all wires} in the radius-\(t\) ball
about \(j\), tensor an arbitrary effect outside. Every layer-\(t\) gate
touching the radius-\((t-1)\) input ball lies entirely in the
radius-\(t\) ball, including every associated detector location. If its
\(k\) slots are replaced, the map for the specified reports is
\(2^{-k}\sum_x\mathcal I_x\). The adjoint takes identity to \(2^{-k}I\).
Other gates cannot touch the smaller input ball. This proves the
inductive identity there even if the complementary effect is entangled
across many sites. After reaching layer zero take the ancillary
expectation. Fixed reported histories make classical choices constants
during this pullback. A measurement whose answer is replaced still
evolves the quantum state by its nonselective channel. Dropping the gate
or fixing its raw result would invalidate the argument.

For the same \(f\), (Adapt.4) holds for every covered site
simultaneously. Define \[
 w_j=1-\mathbf1_{A_j}/q_j,\qquad H_f=\frac12\sum_j w_j Z_j .
\] Then \([E_{f,y},G-H_f]=0\) for all \(y\). The weights depend on \(f\)
alone. This last fact allows the following sum to use a single operator
for the whole tree: \[
 \dot P_f(y)=2\,\mathrm{Re}\langle E_{f,y}^{1/2}\psi_\theta,
                  -i E_{f,y}^{1/2}H_f\psi_\theta\rangle,\qquad
 \sum_{P_f(y)>0}\frac{\dot P_f(y)^2}{P_f(y)}
 \le 4\langle H_f^2\rangle_\theta . \tag{Adapt.5}
\] No weighted Hamiltonian needs to be implemented. Weights of either
sign are legitimate because the equality concerns the derivative. The
same estimate with \(G\) gives the independent cap
\(F_Q=\langle M^2\rangle\) since \(\langle M\rangle=0\).

\subsubsection{Exact overlap count and depth
consequence}\label{ad-exact-overlap-count-and-depth-consequence}

The probability of joint coverage is \(a^{|T_i\cup T_j|}\). Hence \[
 \mathbb E_\pi w_j=0,\qquad
 \mathbb E_\pi w_iw_j=a^{-|T_i\cap T_j|}-1 .
\] This includes the diagonal and fully overlapping sets. The zero for
disjoint cones holds even if all sensor outcomes are correlated. It
follows from the prior on detector flags. No independent-spin or
independent-score assumption is used.

Put \(B_t(j)=\{i:d_L(i,j)\le t\}\), \(C_r=\langle Z_0Z_r\rangle\),
\(C_0=1\), and \[
 n_r=b\sum_{t=1}^D |B_t(0)\cap B_t(r)|.
\] Averaging (Adapt.5) using (Adapt.3) yields the all-size bound \[
 \boxed{\displaystyle F(\theta)\le
 \min\left\{F_Q,\ L\sum_{r=0}^{L-1} C_r(a^{-n_r}-1)\right\}.} \tag{Adapt.6}
\] The correlation is the original one since the angle commutes with
every \(Z_j\). The ring intersections above automatically include
wraparound. At most \(\min(L,4D+1)\) terms can contribute,
\(|C_r|\le1\), and \(n_r\le b(D^2+2D)\). This already implies the
requested uniform estimate, including \(D\) comparable with \(L\). It
also verifies R01\textquotesingle s larger rectangular count
\(bD(2D+1)\).

For \(L>4D\) write \(s=d_L(0,r)\). The exact intersection size per layer
is \((2t+1-s)_+\), where \(x_+=\max(x,0)\). The diagonal exponent is
\(n_0=b(D^2+2D)\). For every other site at least one slot location per
layer is lost, giving \(n_r\le n_0-bD\). There are at most \(4D\) such
contributors. This proves (Adapt.1). Since \(D a^{bD}\) is bounded at
fixed \(p,b\), taking logs when \(F\ge cF_Q\) gives \[
 b(D^2+2D)\log(1/a)\ge \tfrac34\log L-O_{p,b,c}(1).
\] Here the benchmark is proved below. Along \(L\le4D\) the depth
already exceeds the claimed scale. Along any subsequence with bounded
\(D/\sqrt{\log L}\) the linear term divided by \(\log L\) vanishes,
proving (Adapt.2).

\subsubsection{Independent finite-chain
benchmark}\label{ad-independent-finite-chain-benchmark}

The off-diagonal terms of \(H\) in the \(Z\) basis connect the hypercube
with negative matrix elements. Perron--Frobenius therefore gives a
unique positive ground vector, invariant under the spin flip
\(P=\prod_j X_j\) and translations. In particular
\(\langle M\rangle=0\).

Use Majoranas \(A_j=(\prod_{k<j}X_k)Z_j\), \(B_j=(\prod_{k<j}X_k)Y_j\).
Then \(iA_jB_j=X_j\) and \(iB_j A_{j+1}=Z_jZ_{j+1}\) away from the seam.
At the seam \(iB_L A_1=-P Z_LZ_1\) with sites numbered from one. Thus in
the even sector the quadratic form is \(-i B^T(S-I)A\) with the
antiperiodic forward shift \(S\). The quadratic vacuum is even by
continuity from \(S-hI\) at large \(h\) down to \(h=1\), since the
antiperiodic eigenvalues \(e^{ik}\) avoid the positive real axis for
even \(L\).

A real singular value decomposition yields independent pairs with
\(\langle iB'_j A'_k\rangle=\delta_{jk}\) and zero distinct same-type
contractions. Transforming back gives the polar factor of \(S-I\). For
\(k=(2n+1)\pi/L\), \(0\le n<L\), set \(s_L(x)=\sin(\pi x/L)\). The
geometric sum gives \[
 g_d=\langle iB_j A_{j+d}\rangle
 =L^{-1}\sum_k i e^{-ik(d-1/2)}
 =\frac1{L s_L(d-1/2)} .
\] The product of \(r\) adjacent \(ZZ\) bonds contracts by
Wick\textquotesingle s rule to \(\det[g_{1+v-u}]_{0\le u,v<r}\). The
sine Cauchy determinant (ordinary Cauchy after exponentiation) gives,
for \(1\le r\le L/2\), \[
 C_r=[L s_L(1/2)]^{-r}
 \prod_{d=1}^{r-1}
 \left(\frac{s_L(d)^2}{s_L(d-1/2)s_L(d+1/2)}\right)^{r-d}.
\] Replacing \(s_L(x)\) by \(\pi x/L\) changes its logarithm by
\(O((r+r^2)/L^2)\) uniformly. Indeed \(\log(\sin(\pi u)/(\pi u))\)
extends smoothly to zero with vanishing first derivative and bounded
second derivative on \([0,1/2]\). Each bracket contributes a centered
second difference with step \(1/(2L)\). In the linearized product put
\(c_d=-\log(1-1/(4d^2))\). Euler\textquotesingle s sine product gives
\(\sum_{d\ge1}c_d=\log(\pi/2)\). Thus \[
 \log C_r=-r\sum_{d\ge r}c_d-\sum_{d<r}d c_d+O(1)
 =-\tfrac14\log r+O(1),
\] since \(c_d=1/(4d^2)+O(d^{-4})\). Reflection and translation yield
\(F_Q=L\sum_{r=0}^{L-1}C_r=\Theta(L^{7/4})\).

For attainability without noise, use one local \(X\) detector per site
after known bias \(\tau=L^{-2}\) about \(Z\), and compute the parity
offline. The identity \(PMP=-M\) gives odd probability
\(q(\theta)=\langle\sin^2((\theta+\tau)M/2)\rangle\). At zero, \[
 q=\tfrac14\tau^2 F_Q(1+O(L^{-2})),\qquad
 q'=\tfrac12\tau F_Q(1+O(L^{-2})).
\] These follow from \(|\tau M|\le L^{-1}\) in spectral norm.
Consequently \(q'^2/[q(1-q)]=F_Q(1+O(L^{-2}))\). This is a regular local
Fisher comparison. An unbiased deterministic parity at zero would have a
singular score. No finite-sample efficiency follows from this rare-event
calculation.

For a cross-check of the fixed-depth scale, \(iB_{j+1}A_j=Y_jY_{j+1}\)
gives the shifted determinant \(\det[g_{-1+v-u}]\). Dividing the two
Cauchy products cancels the Vandermonde factors and telescopes to \[
 \langle Y_1Y_{1+r}\rangle=-C_r
 \frac{s_L(1/2)^2}{s_L(r-1/2)s_L(r+1/2)}<0 .
\] The sum of noisy \(Y\) signs has zero mean at zero angle, variance at
most \(L\) and slope \((1-2p)L(-g_0)\). Applying score Cauchy--Schwarz
yields \(F\ge4(1-2p)^2L/\pi^2\) with a single detector per site. This
verifies the linear fixed-depth baseline only.

\subsubsection{Adversarial checks, limits and
disposition}\label{ad-adversarial-checks-limits-and-disposition}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Possible failure
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Audit outcome
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Flags become correlated after observing a path & Equation (Adapt.3)
removes the posterior before any overlap calculation. \\
A replaced result leaves physical backaction & Equation (Adapt.4) uses
the adjoint of the full nonselective channel on identity. \\
Gates and active detectors change with the path & Fixed reserved slots
and deterministic cones keep \(H_f\) independent of \(y\). A
path-specific generator would obstruct (Adapt.5). \\
Distant input spins have large correlations & Their terms are multiplied
by zero for disjoint flag sets. Shared flags contribute the exact union
probability in (Adapt.6). \\
A controller repeatedly measures a stored outcome & Each new detector
use consumes capacity and elapsed time. A copied noisy report
contributes no new independent observation. \\
A clean intermediate bit escapes & Outside the experiment. A full clean
intermediate string accessible offline would already permit the biased
parity witness. \\
\end{longtable}

\textbf{Scope.} The proof needs the specified bit cap, fixed positive
independent noise, and the absence of clean classical side channels. The
speed restriction is respected. Freezing the reported path actually
removes any need to estimate classical message correlations. The
geometric induction uses spatial locality of the quantum instruments. No
other noise regime, sharp leading depth coefficient or higher-dimensional
conclusion is claimed.

\textbf{Background.} Related work on noisy metrology includes
\href{https://arxiv.org/abs/2109.01160}{Len et al.} and
\href{https://arxiv.org/abs/2601.00751}{Liu} retained for orientation.
No theorem on adaptive depth is imported from either source. No new
priority search or originality claim. No submission.

\textbf{Scope.} The necessary bound used no requirement that product
ancillas be available. The construction below specifies the ancillary
resource separately.

\subsection{A matching square-root-logarithmic depth construction}
Use one ancillary qubit per site initialized independently in $|0\rangle$.
Use the same known uniform bias $t=L^{-2}$ as in the ideal parity
benchmark and rotate the $X$ measurement basis to the computational
basis. Let $\ell$ be a positive integer and partition the ring into
blocks of lengths between $\ell$ and $2\ell$ (merge a short remainder
into the last full block). In each block, nearest-neighbor CNOTs along
the chain compute the parity of all data bits into the last data qubit.
Copy that parity to the last ancilla, then propagate it along the
ancilla chain with nearest-neighbor CNOTs. All blocks are processed
simultaneously. This is a coherent permutation of basis labels, not
a clean classical report. The two sweeps use at most $4\ell+O(1)$
layers and the initialization is unentangled. Every data wire is available
as in the lower-bound model.

Measure all ancillas projectively in $Z$ in parallel, and repeat this
nondemolition measurement $K=\ell$ times without resetting the
ancillas. On each computational-basis data string the clean ancilla
answers are all copies of its block parity. For an arbitrary superposition
the first measurement has the exact joint Born law of the commuting
block parity projectors: the basis states associated with distinct data
strings remain orthogonal under the coherent circuit, and the preimage
of each ancilla pattern is precisely the corresponding parity sector.
Subsequent clean answers repeat the first ones. Each actual detector
report independently passes through the specified BSC$(p)$,
conditional on the joint block parities, and no raw bit is ever
available to the controller or analyst. The circuit has no feedback
and fits one detector slot per site per layer.

Estimate a block parity by majority of its at least $\ell^2$ reports,
breaking ties with independent fair coins. The decoder acts as a
symmetric channel on that parity with error at most
$\exp[-2(1/2-p)^2\ell^2]$ by the elementary Bernoulli tail bound.
Errors of different blocks are independent conditional on their
parities, and their laws do not depend on the parity values.
The product of block estimates is therefore the ideal global parity
followed by a single symmetric bit channel with flip probability $e$
at most $L\exp[-2(1/2-p)^2\ell^2]$. Taking
$\ell=\lceil\sqrt{4\log L/[2(1/2-p)^2]}\rceil$ gives
$e=O(L^{-3})$. The majority and product are computed offline, as allowed
in the converse.

The ideal odd probability and derivative at signal angle zero obey
\[
 q(0)=\frac{t^2F_Q}{4}(1+O(t^2L^2))=\Theta(L^{-9/4}),\qquad
 q'(0)=\frac{tF_Q}{2}(1+O(t^2L^2)).
\]
The decoded probability is $q_e=e+(1-2e)q$ with derivative
$(1-2e)q'$. Since $e/q(0)\to0$, its Fisher information satisfies
$F_{\rm parity}/F_Q\to1$. Its depth is at most $5\ell+O(1)$.
This gives the matching order with one product auxiliary spin per
site. The next construction removes that assumption.
An executable small-system check of the flagged-transcript bound is
included with the sources.

\subsection{Matching depth with only the data spins}\label{sec:adaptive-dataonly}
The product ancillas are not necessary if intermediate projective
measurements retain the measured spins. The following nonadaptive
circuit uses no ancillary qubits, resets or noiseless classical
reports. Fix the same $t=L^{-2}$, and let
$\rho=2p(1-p)$ and $c=2(1/2-\rho)^2>0$. Let $N$ be the least odd
integer at least $4\log L/c$ and $m=\lceil\sqrt{N}\rceil$.
For sufficiently large $L$, partition into $B=\lfloor L/(m+1)\rfloor$
consecutive blocks, with lengths $\ell_h\in[m+1,2m+1]$ (distribute
the remainder). Run them in parallel.

After the bias and on-site Hadamards, label a block's basis string by
$x=(x_1,\ldots,x_\ell)$. A prefix CNOT sweep
$j\to j+1$ in increasing order maps it bijectively to
$u_j=x_1\oplus\cdots\oplus x_j$; $u_\ell=S$ is the block parity.
Measure all spins projectively in $Z$ for $m$ layers and store
only the noisy reports $Y^-_{j,k}$. Then sweep in decreasing order
$j=\ell-1,\ldots,1$, applying $j\to j+1$ followed by $j+1\to j$.
At each step these two CNOTs take $(u_j,S)$ to $(S,u_j\oplus S)$.
The output is $v=(S,u_1\oplus S,\ldots,u_{\ell-1}\oplus S)$.
Measure the retained spins for another $m$ layers, obtaining
$Y^+_{j,k}$. The inverse is $S=v_1$ and $u_j=v_{j+1}\oplus S$:
no unknown spin was overwritten with a known value. There is one
detector use per site on each measurement layer, and the total depth
is $2+3(\max_h\ell_h-1)+2m\le8m+2$.

Precisely, a report $y$ is described by the instrument
$\mathcal J_y(\sigma)=\sum_z B_p(y\mid z)\Pi_z\sigma\Pi_z$,
where $B_p$ is the binary symmetric channel and $\Pi_z$ the
$Z$-basis projector. Summing over reports gives dephasing, not reset.
Globally write $c_x(\theta)$ for the amplitude in the original
post-Hadamard basis (including the bias). The full noisy law is
\[
 \sum_{x}|c_x(\theta)|^2
 \prod_{h=1}^{B}\prod_{j=1}^{\ell_h}\prod_{k=1}^{m}
 B_p(y^-_{h,j,k}\mid u_{h,j})B_p(y^+_{h,j,k}\mid v_{h,j}).
\]
The first complete projection removes coherences between distinct
prefix strings, and the later fixed gates simply permute those
strings. The latent $x,u,v$ are probability labels, not accessible
records. In particular, no assumption of independence across
the underlying spin labels is needed.

For each $j<\ell_h$, the offline XOR $Y^-_{h,j,k}\oplus Y^+_{h,j+1,k}$
equals $S_h$ plus the XOR of the two corresponding detector errors.
The prefix cancels. The pairs use disjoint detector slots, so their
errors are independent of the input label and of each other, with
flip probability $\rho$. There are at least $m^2\ge N$ such
paired reports per block. Majority on a fixed set of $N$ pairs
has error at most $\exp(-cN)\le L^{-4}$ by Hoeffding's bound.
XOR over the block decisions gives an angle-independent symmetric
flip $r\le B L^{-4}=O(L^{-3})$ on the original global parity.
As above, $q(0)=\Theta(L^{-9/4})$ and the decoded probability and
derivative are $r+(1-2r)q$ and $(1-2r)q'$. Thus the decoded Fisher
fraction tends to one, and so does the fraction of the entire
transcript by data processing and the quantum Fisher upper bound.

The adaptive converse also holds for this smaller resource class.
For every fixed fraction strictly between zero and one the required
depth therefore has order $\Theta(\sqrt{\log L})$ even on the
original spins alone. The proof requires ideal local gates,
repeatable projective measurements, independent classical corruption,
and offline access to intermediate noisy reports. It makes no claim
for destructive readout, terminal-only records, arbitrary gate noise, or an
online global decision. The earlier two-copy Bell result is unchanged.

\subsection{A first-sweep gate fault can remove the recovered information}
The preceding protection is for detector noise, with ideal gates.
We test its specific original-spin decoder under one additional
fault channel: each CNOT in the \emph{first ascending prefix
sweep} independently applies a target bit flip just after the
gate with known probability \(s\), without a flag. All later
controls and genuine retained-spin measurements, including
their original detector noise, are as in Section 8.2. The
input, \(t=L^{-2}\), block partition, and signal generator are
unchanged. We do not allow coherent intervention before the
first complete projection. This is a stochastic Pauli fault
model, not an analysis of coherent rotations or arbitrary
faulty control. It is distinct from ideal-control compensation
for imperfect measurements \cite{len}.

Let \(R\) now be the set of first sites of the blocks,
\(V\) its complement, \(n=|V|\) and \(k\) the minimum block
length. Write \(M_R=\sum_{i\in R}Z_i\), and when \(0<s<1\)
put \(\varepsilon=\min\{s,1-s\}\), \(K_s=(1-\varepsilon)/\varepsilon\).
The Fisher information \(F_{\rm rec}\) of the \emph{full}
actual record at \(\theta=0\) satisfies
\[
 \sqrt{F_{\rm rec}/F_Q}\ \le\
 \sqrt{\langle M_R^2\rangle/F_Q}
      +\tfrac n2(1+\sqrt{K_s})|t|.                             \tag{GF1}
\]
The independent quantum cap \(F_{\rm rec}\le F_Q\) also holds.
The true finite-ring correlation of Section 8.0.5 and
\(k=\Theta(\sqrt{\log L})\) imply the uniform bound
\[
 \frac{F_{\rm rec}}{F_Q}
 \ \le\ \min\!\left\{1,\ C\left(
    \frac1{k^2}+\frac1{kL^{3/4}}+
    \frac1{\varepsilon L^2}\right)\right\}.                    \tag{GF2}
\]
In particular the detector-only result for this architecture
does not extend to any fixed genuinely stochastic
\(0<s<1\). More generally \(\min(s,1-s)L^2\to\infty\) suffices
for the fraction to vanish. This is not a necessary condition,
not a sharp fault threshold, and not an impossibility theorem
for a redesigned decoder.

\paragraph{The actual faults become noisy nonroot input labels.}
After the local Hadamards, in one block write \(x_j\) for an
original computational-basis label and \(e_j\) for the
target flip just after the gate \(j-1\longrightarrow j\),
with \(e_1=0\). The actual measured prefix satisfies
\[
 U_1=x_1,\quad U_j=U_{j-1}\mathbin{\oplus}x_j\mathbin{\oplus}e_j.
\]
Inverse relabeling gives \(y_j=x_j\mathbin{\oplus}e_j\),
with the roots unchanged. This is an identity on basis
vectors for every fixed fault pattern and extends linearly;
it makes no independence assumption on the input Born
labels. Supply the \emph{true} first complete projected
label \(U\) to an enhanced observer. After the actual
projection the retained spins are in the basis state
\(\lvert U\rangle\); all the reported detector errors,
later gates and final projective outcomes are a common
parameter-independent kernel from \(U\). Therefore
\(F_{\rm rec}\le F_y\) by classical Fisher data processing.
This enhancement does not allow coherent access to the
preprojection quantum state.

\paragraph{A diagonal-effect bound for the noisy spins.}
In the post-Hadamard basis the probe before the prefix is
\(w=e^{-itG}\phi=a+ib\), \(\phi\) real, with
\(G=G_V+G_R=\tfrac12\sum_i X_i\).
The effect \(E_y\) of \(y\) is diagonal: it fixes the clean roots
and weights the other bits by their BSC probabilities. For
\(i\in V\), a bit flip preserves the support and changes each
weight by a factor at most \(K_s\). Thus for every vector \(z\),
\[
 \|E_y^{1/2}G_V z\|\le\tfrac n2\sqrt{K_s}\,\|E_y^{1/2}z\|,
 \qquad \|G_V\|\le n/2.
\]
The reality of \(G\) and \(\phi\) gives
\(\|b\|^2=\|\sin(tG)\phi\|^2\le t^2 F_Q/4\).
At \(q_y=\langle w,E_yw\rangle>0\) split the score
numerator into \(D_V(y)+D_R(y)\) for the two generators.
For either \(A=V,R\),
\[
 D_A(y)=2\big[a^T E_yG_A b-b^T E_yG_Aa\big].
\]
For the first term with \(A=V\), division by \(\sqrt{q_y}\)
and Cauchy bounds its magnitude, before the factor 2, by
\(\|E_y^{1/2}G_Vb\|\). Summing squared bounds uses
\(\sum_y E_y=I\).
For the second term, the weighted operator bound gives,
after the same division, \((n/2)\sqrt{K_s}\|E_y^{1/2}b\|\).
The triangle inequality in this score norm yields
\(\|D_V/\sqrt q\|_2\le n(1+\sqrt{K_s})\|b\|\).
For roots, whose flips need not preserve the support, instead
use the ordinary quantum score bound
\[
 \|D_R/\sqrt q\|_2\le 2\|G_Rw\|
              = \sqrt{\langle M_R^2\rangle}
\]
by completeness and \([G_R,G]=0\). Scores of zero-probability
outcomes are omitted in the ordinary Fisher definition; their
first derivatives vanish. The same inequalities at nearby
angles with \(t+\theta\) give the upper bound if a continuous
Fisher limit is used. These arguments prove (GF1) without
assuming independent root and nonroot scores.

By the correlation estimate in Section 8.0.5, the root at
cyclic block displacement \(j\) is at ring distance at
least \(k\min(j,|R|-j)\); both cyclic arcs include the
corresponding complete blocks. Thus
\(\langle M_R^2\rangle\le C(|R|+k^{-1/4}|R|^{7/4})\).
Use \(|R|\le L/k\), \(F_Q\asymp L^{7/4}\), and
\(t=L^{-2}\) in (GF1) to obtain (GF2).

\paragraph{Known deterministic masks and a sufficient low-fault regime.}
At \(s=0\) this is the original decoder. At \(s=1\) every
nonroot input label is complemented after the inverse prefix
description. Correct the known mask \emph{in the decoded
parity}, not by changing the hardware sweep; the two-stage
XOR identity applies to whatever projected string occurred.
The original detector parity error \(r_d=O(L^{-3})\) is
unchanged. More generally correct this same deterministic
mask when \(s>1/2\). The remaining independent faults have
odd parity with probability
\(r_g=\tfrac12[1-(1-2\varepsilon)^n]\le n\varepsilon\),
independent of the true input. The two-stage symmetric
detector error is conditional on the projected label with
constant probability, so its parity composes with this
independent flip. The decoded parity flip probability is
\(r_g+r_d-2r_gr_d\). Using
\(q(0)\asymp L^{-9/4}\) and the parity formula from Section 8.2,
the decoded record retains \(1-o(1)\) of \(F_Q\) if
\(\varepsilon=o(L^{-13/4})\), and at the exact endpoints.
This sufficient protection and (GF2) leave a genuine gap
in the shrinking-noise regimes; no full-record crossover
is claimed. In particular the sequence \(s_L=1-L^{-5}\)
illustrates why \(s_L L^2\to\infty\) without the
\(\min\{s,1-s\}\) qualification is not sufficient for
vanishing. Neither gate-fault result changes the earlier
two-copy Bell-information experiment.

\subsection{Shrinking gate faults: improved converse and an exact score reduction}
\label{sec:shrinking-faults}
Keep the physical circuit, input, fixed bias \(t=L^{-2}\),
block roots and noise model of Section 8.3. Write
\(\epsilon=\min(s,1-s)\) after correcting the known mask.
For this architecture and any sequence with
\(\epsilon L^3\to\infty\), the Fisher fraction of the full
actual record tends to zero. In the smaller-noise window
\(\epsilon\le C L^{-3}\), we also reduce the enhanced-label
Fisher fraction to a scalar average in the \emph{actual}
critical-chain amplitudes. It shows which likelihood ratios,
not just the global odd probability, can influence the
enhanced crossover. This does not identify the optimal
threshold inside the remaining window or analyze a changed
decoder. This stochastic gate-fault analysis differs from
\href{https://arxiv.org/abs/1703.10417}{interaction-based
compensation of detection noise with ideal controls}.

In the post-Hadamard coordinates, let
\(\varphi\) be the real normalized even ground state,
\(G=\tfrac12\sum_i X_i\), \(u=G\varphi\), \(F_Q=4\|u\|_2^2\).
Let \(R\) be the roots, \(V\) the nonroots, \(n=|V|\),
\(G_R=\tfrac12\sum_{i\in R}X_i\), and \(G_V=G-G_R\).
Let \(F_R=4\|G_R\varphi\|_2^2=o(F_Q)\) by the root estimate
of Section 8.3. The physical enhanced observer gets the actual
projected string, invertibly relabeled as \(y=x\oplus e\);
the ordinary record remains its parameter-independent
postprocessing. Write \(F_y\) for the enhanced Fisher information
and \(F_{\rm rec}\) for the actual record.
The parity of a string here is its post-Hadamard \(Z\)-parity;
each \(X_i\) reverses it.

\paragraph{A one-fault denominator bound.}
At zero signal write \(e^{-itG}\varphi=a+ib\), where
\(a=\cos(tG)\varphi\) is even and \(b=-\sin(tG)\varphi\)
is odd. Let \(P_0=(1-\epsilon)^n\), \(P_1=\epsilon(1-\epsilon)^{n-1}\),
and \(p(y)\) be the enhanced outcome law at this angle.
The derivative of the law splits into its no-fault part and
the error-pattern part containing at least one fault. For the
latter, its norm after division by \(\sqrt{p}\) is at most
\(\sqrt{(1-P_0)F_Q}\): pointwise \(p\) is no smaller than
the contribution from that event, and the normalized law
conditional on that event is a fixed, parameter-independent
classical channel applied to the clean basis measurement.
No clean event flag is given to either observer. Zero-probability
terms use the usual score convention.

The no-fault derivative on even strings is
\(2P_0 a_y(Gb)_y\); the corresponding score norm is at most
\(2\|Gb\|_2\) since \(p(y)\ge P_0 a_y^2\).
On odd strings the no-fault derivative is
\(-2P_0 b_y(Ga)_y\). Its root part has score norm
at most \(2\|G_R a\|_2\le\sqrt{F_R}\), from
\(p(y)\ge P_0 b_y^2\) and commutativity with \(G\).
For the remaining part keep the actual exactly-one-fault
contributions to the denominator:
\[
   p(y)\ge P_1\sum_{i\in V}a_{y^i}^2,\qquad
   |(G_Va)_y|^2\le \frac{n}{4}\sum_{i\in V}a_{y^i}^2 .
\]
Here \(y^i\) is the one-bit neighbor. Consequently its score
norm is at most \(P_0\sqrt{n/P_1}\|b\|_2\le
\sqrt{n/\epsilon}\|b\|_2\).
Since \(\|b\|\le |t|\sqrt{F_Q}/2\),
\[
 \sqrt{F_y/F_Q}\le
    \tfrac12 L|t|+\sqrt{F_R/F_Q}
         +\tfrac12 |t|\sqrt{n/\epsilon}+\sqrt{n\epsilon}.
 \tag{SF1}
\]
If \(\epsilon L^3\to\infty\) and \(n\epsilon\to0\) this
vanishes. In general replace \(\epsilon\) by
\(\widetilde\epsilon=\min(\epsilon,L^{-5/2})\) on the right.
An enhanced channel with the corrected larger error is a
classical BSC postprocessing of the one at the smaller error,
on the exact same nonroot coordinates. This proves vanishing
throughout the stated regime, including fixed nontrivial fault
rates. Data processing transfers this upper conclusion to
\(F_{\rm rec}\), without reversing the enhancement inequality.

\paragraph{An enhanced score reduction for \(\epsilon=O(L^{-3})\).}
For odd \(y\) define the genuine neighboring weight
\[
     S_y=\sum_{i\in V}\varphi_{y^i}^2,\qquad
     \pi_L(y)=\frac{u_y^2}{\|u\|_2^2}.
\]
This is a probability law over the odd sector, with zero
weights omitted. Uniformly for \(\epsilon\le C L^{-3}\),
\[
 \frac{F_y}{F_Q}
   = \sum_{y:\,u_y\ne0}
         \pi_L(y)\,
         \frac{1}{1+\epsilon S_y/(t^2u_y^2)}
       +o(1).
 \tag{SF2}
\]
This statement averages a nonlinear function of the local
Ising source-to-contamination ratios; it does not replace them
by their mean.

To prove (SF2), the even no-fault contribution and the whole
derivative contribution containing at least one fault have
score norm \(o(\sqrt{F_Q})\) by the first two estimates above
for these terms. On odd outcomes use the no-fault derivative
alone. Replacing \(Ga\) there by \(u\) changes its score
vector by \(o(\sqrt{F_Q})\), since
\(\|Ga-u\|\le C(tL)^2\|u\|\) and
\(|P_0 b_y|/\sqrt{p(y)}\le1\).
Write its denominator as \(p(y)=\beta_y^2+c_y^2\),
where \(\beta_y=\sqrt{P_0}\,b_y\) and \(c_y\ge0\).
The ideal comparisons are \(\beta_y^*=-tu_y\) and
\(c_y^*=\sqrt{\epsilon S_y}\).

We have \(\|\beta-\beta^*\|=o(|t|\|u\|)\) by the sine
expansion, \(1-P_0=O(n\epsilon)\), and \(|t|L\to0\).
The squared norm of the excess in the odd-sector
probabilities beyond no faults and one fault is bounded by
\[
 C\{(n\epsilon)^3+(n\epsilon)^2\|b\|^2\}.
\]
Indeed only an odd number of faults can bring an even input
to odd, so the even input first contributes at three faults
beyond the one-fault term; an odd input first contributes
at two faults beyond the no-fault term. The displayed bound
is \(o(t^2\|u\|^2)\) because \(n\epsilon=O(L^{-2})\)
and \(t^2F_Q\asymp L^{-9/4}\).
Removing this excess from \(c_y\) changes its vector norm
by at most the square root of that mass.
The square root of the one-fault odd contribution has vector
entries \(\sqrt{P_1}(\sum_{i\in V}a_{y^i}^2)^{1/2}\).
Using the Euclidean reverse triangle inequality on each
neighbor vector,
\[
 \|c-c^*\|\le o(|t|\|u\|)
        +\sqrt{P_1 n}\,\|a-\varphi\|
        +|\sqrt{P_1}-\sqrt{\epsilon}|\sqrt n
        =o(|t|\|u\|).
\]
Here \(\|a-\varphi\|\le C t^2L\|u\|\) and
\(|\sqrt{P_1}-\sqrt{\epsilon}|\le C\sqrt{\epsilon}\,n\epsilon\).
For two real two-vectors \(z,z_*\) with \(z_*\ne0\),
normalizing changes their direction by at most
\(2\|z-z_*\|/\|z_*\|\); use the zero vector convention when
\(z=0\). Multiplication by \(|u_y|\) cancels this denominator
because \(\|(\beta_y^*,c_y^*)\|\ge |t|\,|u_y|\).
Thus the normalized score
\(-2\sqrt{P_0}u_y\beta_y/\|(\beta_y,c_y)\|\) differs from
\[
  2t u_y^2/\sqrt{t^2u_y^2+\epsilon S_y}
\]
by \(o(\sqrt{F_Q})\) in squared-summable norm. Squaring and
dividing by \(F_Q\) proves (SF2). This argument only needs
amplitude norm estimates and the true parity support, not
asymptotic probabilities of individual Ising strings.

\paragraph{An actual measurement at the smaller scale.}
The existing terminal parity statistic is still accessible.
Correcting its deterministic mask, the exact gate contribution
to the parity-channel flip is
\((1-(1-2\epsilon)^n)/2\) and the detector contribution is
\(O(L^{-3})\); composition is the independent symmetric
bit channel of Section 8.3. The ideal biased probability is
\(q(0)\sim t^2F_Q/4\) and its derivative
\(q'(0)\sim t F_Q/2\).
The same parity statistic on the \emph{actual transcript}
therefore achieves
\[
  \frac{F_{\rm parity}}{F_Q}
       =\frac{1}{1+4n\epsilon/(t^2F_Q)}+o(1)
       \qquad(\epsilon=O(L^{-3})).
 \tag{SF3}
\]
For (SF3), \(n\epsilon=o(1)\), and the detector error is
\(o(q(0))\); the gate parity rate is
\(n\epsilon(1+O(n\epsilon))\). These relative estimates
also give the displayed additive error if the ratio
\(4n\epsilon/(t^2F_Q)\) diverges in that window.
If that ratio tends to a finite \(\lambda\), the
accessible parity retains fraction \(1/(1+\lambda)\).
For comparison, Jensen's inequality in (SF2) gives
the same lower bound on the enhanced fraction because
\(\sum_{u_y\ne0}S_y\le n\). Equality in this comparison,
or a strict enhanced-versus-parity gain, depends on the
actual distribution under \(\pi_L\), not on the one
moment alone. The exponents \(13/4\) and \(3\) are
respectively a demonstrated parity scale and an
all-record vanishing scale for this circuit; we do not
identify a common sharp threshold between them.

\subsection{Changing the operating bias, not the faulty decoder}
\label{sec:operating-bias}
The bounds in Sections 8.3--8.4 fix \(t=L^{-2}\). We now
change only the known common rotation in that same single-copy
experiment. This is a different calibration allowance, not a
refinement of the shrinking-noise converse at its old bias.
Keep the block partition, first-sweep gate faults and all detector
reports intact; retain only the \emph{actual decoded parity}.
Let \(n\) be the number of first-sweep CNOTs and
\(\epsilon=\min(s,1-s)\) the corrected fault probability.
Put \(\sigma_L=\sqrt{F_Q}=\sqrt{\langle M^2\rangle}\) and
\[
 \eta_L=(1-2r_d)(1-2\epsilon)^n ,
\]
where \(r_d=O(L^{-3})\) is the actual detector-parity error for
this decoder, independent of the input. This section assumes
the known reference rotation can be set at order
\(\sigma_L^{-1}\asymp L^{-7/8}\) with constant-factor precision.

\begin{theorem}[Fault tolerance of the decoded parity with calibrated bias]
The supremum over known operating biases of the retained
parity Fisher fraction is \(\Theta(\eta_L^2)\), with constants
uniform in \(L,\epsilon\) for large \(L\). A bias
\(t=c/\sigma_L\) for a fixed small \(c>0\) attains this order,
and any \(t\sigma_L\) in a fixed sufficiently small positive
compact interval does as well. In particular the parity
retains a fraction bounded away from zero exactly along
sequences with \(L\epsilon=O(1)\). At \(\epsilon=1/2\) its
Fisher information is zero at every bias.

For two local signs \(\theta=\pm u/\sigma_L\), with a fixed
\(0<u<c/2\), the least deterministic hard number of trials
using this decoded bit to attain worst-sign error \(1/4\) is
\(\Theta(\eta_L^{-2})\) when \(\eta_L>0\) and is infinite
when \(\eta_L=0\). The lower bound allows the known bias to
vary in response to earlier decoded bits. These statements
do not characterize the full transcript at a changed bias.
\end{theorem}

\paragraph{The original hardware gives the same bit channel at every bias.}
An independent target flip just after the \(j\)-th ascending CNOT
becomes a flip in the corresponding nonroot input coordinate
on inverting the prefix permutation; it propagates through later
prefix cells before that inversion. Thus, given any clean post-Hadamard
string, the projected prefix is the prefix of that string plus
the independent nonroot mask in input coordinates. This statement
holds on the full basis, not only near the even sector, since
the noisy quantum map is a classical mixture of basis permutations
before the complete projection. The paired XOR in Section 8.2
cancels the shared prefix value for every projected string.
Its errors come from disjoint detector slots, independent of that
string and of the first-sweep mask. Majority and the block XOR
therefore give the very same symmetric detector-parity error
\(r_d\). The product of the gate and detector attenuations is
exactly \(\eta_L\). The known deterministic sign when \(s>1/2\)
is corrected as in Section 8.3.

\paragraph{One fixed working bias and an all-bias converse.}
Since the ground state is even and global parity reverses \(M\),
the ideal parity odd probability at total angle \(x=t+\theta\)
is
\[
 p(x)=\tfrac12(1-\langle\cos(x M)\rangle),\qquad
 p'(x)=\tfrac12\langle M\sin(xM)\rangle .
\]
Here the expectations refer to the original order magnetization
in the unrotated physical ground state; post-Hadamard they are
the same moments of \(2G\). The equal-time fourth-moment bound
from Section 4 applies to exactly this state: use the finite
positive-temperature, ferromagnetic zero-field classical Trotter
cylinder, sum the Lebowitz inequality on one spatial slice and
then take the Trotter and fixed-\(L\) ground-state limits.
Coincident indices obey the inequality by the spin-square
identity and nonnegative two-point functions. Thus
\(\langle M^4\rangle\le3\sigma_L^4\). Taylor inequalities give,
for \(a=x\sigma_L>0\),
\[
 \frac{a^2}{4}-\frac{a^4}{16}\le p(x)\le\frac{a^2}{4},
 \qquad
 \frac{p'(x)}{\sigma_L}\ge\frac a2-\frac{a^3}{4}.
\]
Both \(p\) and \(1-p\) are uniformly positive on any fixed compact
\(a\)-interval of sufficiently small positive values, and \(p'\)
has order \(\sigma_L\) there. The actual bit has probability
\(q=\frac12+\eta_L(p-\frac12)\) and \(q'=\eta_L p'\).
Since \(q(1-q)\le1/4\), the claimed fixed-bias lower bound follows.
Conversely \(q(1-q)\ge p(1-p)\) at every \(x\). The classical
Fisher information of the ideal parity is at most \(F_Q\),
also in a continuous limit at a degenerate probability.
Consequently the actual parity Fisher information is
at most \(\eta_L^2 F_Q\) at \emph{every} bias. With \(n\asymp L\)
and \(r_d=o(1)\), the criterion for a nonzero retained fraction
follows; no assertion about the other data in a transcript is used.

\paragraph{Fixed-sign trial cost.}
At \(t=c/\sigma_L\), the two probabilities of the actual decoded
bit differ by a positive constant times \(\eta_L\) for fixed \(u\):
integrate the displayed derivative bound over the interval
\([c-u,c+u]/\sigma_L\). A fixed midpoint test with independent
trials needs \(O(\eta_L^{-2})\) samples. For the converse, when
\(\eta_L\le1/2\) all bit probabilities lie in \([1/4,3/4]\).
At any history and any common choice of bias their two conditional
probabilities differ by at most \(\eta_L\), giving per-trial
relative entropy \(O(\eta_L^2)\). A bias randomization can be
included in the transcript since its conditional law is the
same under both signs. The chain rule, padding an early stop to
its deterministic cap, and Pinsker's inequality imply the
matching lower bound. When \(\eta_L>1/2\) at least one trial
is needed, which suffices for this order; at \(\eta_L=0\)
the signs alias exactly for the bit. This decision concerns
the chosen readout, not a hardware-wide fault threshold.

\begingroup\small\input{two-copy-fault.tex}
\input{few-control-faults.tex}
\input{bell-endpoint.tex}
\input{arc-escape}
\input{extension}
\input{syndrome}
\input{static-mask}

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\section*{Data and code availability}
This is a theoretical study; no empirical datasets were generated. Finite diagnostic scripts and their recorded outputs are included in the supplementary archive. The analytic proofs do not rely on these finite diagnostics.

\endgroup
\end{document}

%% file: two-copy-fault.tex
\section{Local Fisher information of the original two-copy Bell circuit}
We return to the \emph{two-copy} experiment with no coherent
decoder and independent input ground states. This section
changes neither the single-copy prefix circuit above nor the
signed finite-angle experiment at the start of the paper. The
signal acts on row B alone, with \(G=I_A\otimes M_B/2\) and total
angle \(t=\theta+\beta\). Fix the known bias \(\beta=L^{-2}\)
and evaluate local Fisher information in \(\theta\) at zero.
The pure-state benchmark is \(V_L=4\|G\Psi_0\|^2=
\langle M^2\rangle=\Theta(L^{7/4})\), with zero mean generator
by the real even ground state and the finite-ring computation
above.

\begin{theorem}[Which Bell label is corrupted matters]
Independent post-CNOT target \(X\) faults in the original
sitewise Bell circuit, at any fixed probability, leave a
full-record Fisher fraction tending to one at the stated bias,
when the control labels are clean. In contrast, adding a fixed
positive control-bit symmetric flip probability \(q\in(0,1/2)\)
gives full-record Fisher information \(O_q(L^{-2} V_L)\),
hence \(O_q(L^{-1/4})\), including all information accessible
from the noisy labels. The upper bound also applies to
independent per-site confusion channels that have uniformly
comparable report likelihoods when only the ideal control label
is toggled. No finite-angle equivalence or sharp converse rate
is implied.
\end{theorem}

\paragraph{The clean label and a legal parity.}
For \(U_B=(H_A\otimes I_B)\operatorname{CNOT}_{A\to B}\),
the output bits \(a,b\) report signs of \(X_AX_B,Z_AZ_B\)
respectively. A target \(X\) after CNOT commutes through
the control Hadamard and merely flips \(b\).
The marginal of the actual control bits is unchanged
regardless of the fault probability; their product is a report
of \(P_AP_B\), with \(P=\prod_j X_j\).
For \(\Psi_t=\psi_A\otimes e^{-itM/2}\psi_B\), \(PMP=-M\)
and \(P\psi=\psi\) give its odd-parity probability
\[
 q_{\rm odd}(t)=\tfrac12(1-\langle\cos(tM)\rangle).
\]
This statistic neither uses the latent target labels nor
reconstructs the swap. Its binary Fisher information is
\((q_{\rm odd}')^2/[q_{\rm odd}(1-q_{\rm odd})]\).
Since \(\|M\|\le L\) and \(\langle M^4\rangle\le L^2 V_L\),
at \(t=L^{-2}\) this equals \(V_L(1+O(L^{-2}))\).
Classical data processing and the pure-state bound trap
the full report between this value and \(V_L\).
At zero reference and fixed \(L\), the limiting information
as \(t\to0\), \(t\ne0\), also equals \(V_L\) since
\(q_{\rm odd}(t)\sim t^2 V_L/4\). This is a nonregular limit;
the exact zero-angle law is even and neither regular pointwise
Fisher nor sign identifiability is claimed there.

\paragraph{A bound on the actual full report.}
In the real Bell basis
\(\lvert a,b\rangle=2^{-1/2}\sum_{x=0}^1(-1)^{ax}
\lvert x,x\oplus b\rangle\), \(Z_B\) toggles \(a\) and
multiplies by \((-1)^b\), without changing \(b\).
For a report \(y\), let \(D_y\) be the diagonal POVM effect
on true Bell labels, the product of the per-cell report
probabilities. Suppose each local likelihood pair obtained
by toggling \(a\) has both entries zero or both positive,
and in the latter case their ratio in either direction
is at most \(R\), independent of \(L\). Every fixed strictly
positive local confusion matrix satisfies this, without
invertibility. A control BSC with independent arbitrary target
mistakes satisfies it with \(R=(1-q)/q\), including deterministic
target faults. Because the support of \(D_y\) is invariant
under each toggle, restrict to it. Set
\(H_y=D_y^{1/2}G D_y^{-1/2}\) on that support. It need not
be selfadjoint. Each individual weighted toggle has norm
at most \(\sqrt R\), whence \(\|H_y\|\le K=L\sqrt R/2\).

Write \(v_y(t)=D_y^{1/2}\Psi_t=e^{-itH_y}v_y(0)\),
\(p_y(t)=\|v_y(t)\|^2\), \(U_y=\|H_yv_y(0)\|\).
The vectors at zero and \(H_y\) are real in this basis, so
\(2\operatorname{Re}\langle v_y(0),v'_y(0)\rangle=0\).
Exponentiating the norm bounds gives
\[
 \begin{split}
 p_y(t)&\ge e^{-2K|t|}p_y(0),\\
 \|v_y(t)-v_y(0)\|&\le |t|e^{K|t|}U_y,\qquad
 \|v'_y(t)\|\le e^{K|t|}U_y,\\
 \|v'_y(t)-v'_y(0)\|&\le K|t|e^{K|t|}U_y.
 \end{split}
\]
The denominator bound uses the inverse exponential, not a
unitary assumption on \(H_y\). In particular a zero-probability
cell here stays zero at all angles, so it is never an omitted
singular source of information. Subtracting the zero derivative
term and using \(U_y\le K\sqrt{p_y(0)}\) gives
\[
 |p_y'(t)|\le 4|t|K e^{2K|t|}\sqrt{p_y(0)}\,U_y .
\]
As \(\sum_yU_y^2=\sum_y\|D_y^{1/2}G\Psi_0\|^2=V_L/4\)
by the exact POVM completeness relation, the full Fisher sum
is bounded by \(R t^2 L^2 e^{3L\sqrt R|t|}V_L\).
At \(\beta=L^{-2}\) this yields the stated loss without throwing
away any reports. Failure of this likelihood condition is
not a converse for every other channel; clean control bits
give the explicit contrasting case above. Fixed control noise
is not a claim about a joint limit of vanishing noise and
increasing size or about a different known bias.

%% file: few-control-faults.tex
\section{A narrower crossover window for the two-copy control fault}
At the same known bias \(\beta=L^{-2}\), with any fixed target-bit
BSC noise and a control-bit flip probability \(q=q_L\), the actual
full transcript obeys
\[
 \frac{I_{\mathrm{full}}(\beta,q)}{V_L}
 \le C\left(L^{-2}+\frac{L^{-3}}{q}+Lq\right)
 \quad (0<q\le 1/2).
 \tag{FC.1}
\]
In particular the full transcript has vanishing Fisher fraction
whenever \(q\gg L^{-3}\), by monotonicity under further independent
control-label noise for rates where \(Lq\) is not small.
The actual control parity benchmark satisfies, for \(Lq\to0\),
\[
 \frac{I_{\mathrm{par}}(\beta,q)}{V_L}
   =(1+o(1))\left(1+\frac{4Lq}{\beta^2 V_L}\right)^{-1}.
 \tag{FC.2}
\]
Thus \(q=O(L^{-13/4})\) retains a nonzero fraction and
\(q=o(L^{-13/4})\) retains the full fraction. This is a crossover
bracket for the exact physical circuit, not an assertion of a
sharp threshold between its ends.

Here is a direct proof of (FC.1) using the true denominators at
the biased angle. Let \(E_y\) be the full target-noisy effects
without control noise, and \(V_L=4\|G\Psi_0\|^2\).
Write \(h=\cos(tG)\Psi_0\), \(j=\sin(tG)\Psi_0\).
They are real and have opposite latent control parities;
\(h'=-Gj\), \(j'=Gh\). In a fixed label \(y\), \(E_y\)
has exactly its specified control parity.
The true distribution is a mixture of the no-control-fault law,
weighted by \(w_0=(1-q)^L\), and the fault-pattern laws of total
weight \(1-w_0\). The score numerator decomposes accordingly.
In its squared norm with the true probabilities in the denominator,
the nonzero-pattern part contributes at most \((1-w_0)V_L\),
by Cauchy--Schwarz across the hidden patterns and monotonicity
of Fisher information for each pattern's relabeling and target noise.
The pattern is not part of the available transcript.
The square of the sum of the two score contributions is bounded by
twice the sum of squares.

For even labels, the squared no-fault score contributes at most
\(4w_0\|Gj\|^2=O(t^2L^2 V_L)\), using the no-fault even
probability as a lower bound for the true denominator.
For odd labels, the signed Bell action gives
\[
 \|E_y^{1/2}Gh\|^2
 \le \frac L4\sum_{i=1}^L\|E_{y\oplus e_i}^{1/2}h\|^2 .
\]
The sign depends on the actual latent target label but has
modulus one, and its weight is unchanged at that label.
The true denominator includes the entire sum on the right
with per-pattern weight \(w_1=q(1-q)^{L-1}\).
Thus the odd no-fault score,
\(2w_0\mathrm{Re}\langle E_y^{1/2}j,E_y^{1/2}Gh\rangle\),
has summed squared norm at most
\(Lw_0^2\|j\|^2/w_1=O(t^2 LV_L/q)\).
This uses the actual even state at \(t\), not a Taylor
substitute for the probabilities in the denominator.
At a zero-denominator cell the corresponding score term is
zero or is treated by the same bound in the continuous limit.
Together with \(1-w_0\le Lq\) and \(t=\beta\) this proves (FC.1).
For \(q\gg L^{-3}\) one can compare to
\(\min(q,L^{-2})\) by BSC composition so that all
three terms tend to zero.

For (FC.2), the observed global parity mean is
\((1-2q)^L z(t)\) with \(z(t)=\langle\cos(t M)\rangle\);
target-label faults do not affect it. The physical magnetization
has \(\|M\|\le L\), so
\(z(\beta)=1-\beta^2V_L/2+O(\beta^4L^2V_L)\) and
\(z'(\beta)=-\beta V_L[1+O(\beta^2L^2)]\).
Insert these into the exact binary Fisher formula
\(I=(1-2q)^{2L}(z')^2/[1-(1-2q)^{2L}z^2]\).
The denominator is \((1+o(1))(4Lq+\beta^2 V_L)\),
uniformly when \(Lq\to0\), even when the contributions are comparable.
This gives (FC.2) since \(V_L=\Theta(L^{7/4})\).
The source assumptions, reference preparation, measured variables,
and all other energy and causal resources are unchanged.

\paragraph{An observed-label formula inside the window.}
For odd control strings \(x\) and actual target reports \(v\), let
\(y=(x,v)\), let \(u=G\Psi_0\), and set
\[
 W_y=\sum_b T(v|b)|u(x,b)|^2,\qquad
 S_y=\sum_{i,b}T(v|b)|\Psi_0(x\oplus e_i,b)|^2 .
\]
Then \(\sum_y W_y=V_L/4\), \(\sum_y S_y=L\), and, uniformly for
\(q\le C L^{-3}\),
\[
 \frac{I_{\mathrm{full}}}{V_L}
  =\sum_{W_y>0}\frac{4W_y}{V_L}
             \frac{\beta^2W_y}{\beta^2W_y+q S_y}+o(1).
 \tag{FC.3}
\]
The target mixture is inside both quantities. Revealing the latent
target before taking the ratio would generally change this expression.

To verify the uniform error, work in the score norm with the true
denominator. The even no-fault score and the sum of nonzero-mask
scores have norm \(O(L^{-1}\sqrt{V_L})\) by the preceding bounds.
In the retained odd no-fault score replace \(Gh\) by \(u\),
at norm cost at most \(2\|Gh-u\|=O(L^{-2}\|u\|)\);
the denominator contains the corresponding no-fault odd mass.
Scale the odd amplitude vector for report \(y\) by the square
roots of its target likelihoods and by \(\sqrt{w_0}\); denote
the resulting vector by \(Z_y\). Append the nonzero-mask
square-root probability \(c_y\), so the denominator is
\(\|(Z_y,c_y)\|\). The aggregate deviation of \(Z_y\) from the
weighted \(\beta u\) vectors is \(O(L^{-2}\beta\|u\|)\)
by the sine Taylor bound. The aggregate deviation of \(c_y\)
from \(\sqrt{qS_y}\) is \(o(\beta\|u\|)\):
in an odd report, masks beyond the first two contributions need
at least three flips from even latent parity or two from odd.
Their total probability is at most
\(C[(Lq)^3+(Lq)^2\|j\|^2]\).
Their square roots can be removed at norm cost at most the
square root of this quantity. In the one-flip contribution,
the reverse triangle inequality for the neighboring amplitude
lists bounds the replacement error by
\(\sqrt{w_1L}\|h-\Psi_0\|+
|\sqrt{w_1}-\sqrt q|\sqrt L\).
Here \(\|h-\Psi_0\|=O(\beta^2 L\|u\|)\) and the last term is
\(O((Lq)^{3/2})\); both terms are \(o(\beta\|u\|)\).
Finally, comparing the two unit directions of the augmented
vectors costs at most twice their difference divided by the
leading vector norm. The latter is at least \(\beta\sqrt{W_y}\),
so the numerator weight \(\sqrt{W_y}\) cancels this possible
small denominator even in rare cells. The aggregate score
error is \(o(\|u\|)\), proving (FC.3).
The remaining critical-scale question is a property of the
signal-weighted distribution of \(W_y/S_y\) in the actual
Ising model, not of a hypothetical parity code.

%% file: bell-endpoint.tex
\section{A full-record converse at the control-fault endpoint}
\begin{theorem}
For the two-copy Bell readout of the preceding section, at bias
\(\beta=L^{-2}\), let \(q\le 1/2\) be the independent control-bit
fault rate. For \(qL^3\sqrt{\log L}\to\infty\) the complete
observed record has vanishing Fisher fraction. This includes
\(q=\kappa L^{-3}\) for every fixed \(\kappa>0\), uniformly in the
native target-bit fault probability.
\end{theorem}
\begin{proof}
Use the actual mixed weights \(W,S\) of the preceding section:
\(W\) is the squared signal amplitude averaged over latent target
bits; \(S\) sums the single-control-fault null likelihoods with
the same target mixing. Write \(\pi=4W/V_L\) and \(H=4W/(LS)\), with
\(H=0\) on zero signal cells, \(V_L\asymp L^{7/4}\) the ideal
information. For \(q\le C L^{-3}\) the preceding full-record
reduction gives
\[
 \frac{\mathcal F_{\rm full}}{V_L}
 =\E_{\pi}\frac{H}{H+4qL^3}+o(1).
\]
It suffices to prove \(\E_\pi H=O(1/\sqrt{\log L})\).

Use the finite even ground state's Majoranas
\(A_j=(\prod_{i<j}X_i)Z_j\), \(B_j=(\prod_{i<j}X_i)Y_j\).
A clean Bell Pauli word selects subsets \(I,J\) of \(A,B\).
Distinct same-type contractions vanish. Its Gaussian expectation
vanishes if \(|I|\ne|J|\); otherwise its absolute value is
\(|\det Q_{J,I}|\), where \(Q\) is the real orthogonal antiperiodic
sine-Cauchy cross matrix from the original two-copy construction.
In particular the clean label probability is
\(2^{-L}\det(Q_{J,I})^2\). It equals the probability of the occupied
vertices \((I^c,J)\) under the rank-\(L\) projection distribution
from \(U=2^{-1/2}(\mathbf 1,Q)^{\mathsf T}_{\rm block}\), meaning
the vertical stacking of identity and \(Q\).
Expanding along identity rows gives exactly that determinant squared.
Thus for \(\Delta_i=1_{i\in I}-1_{i\in J}\), the occupation number
at site \(i\) minus one is \(-\Delta_i\).

We need an anti-concentration estimate uniform in the number of
intervals. If \(m\) consecutive intervals have endpoints at least
\(R=\lfloor\sqrt L\rfloor\) from the two ends and from their neighbors,
then their charges \(C_h=\sum_{i\in I_h}\Delta_i\) have every joint
atom bounded by \((C/\sqrt{\log L})^m\).
Indeed apply a common phase \(t_h\) on both vertices of each interval,
and zero outside, writing \(D\) for this diagonal unitary and
\(K=UU^*\). Cauchy--Binet gives the characteristic modulus
\(|\det(U^*DU)|\), bounded by
\[
 \exp\left(-\frac14\sum_{v,w}|K_{vw}|^2
                |e^{it_v}-e^{it_w}|^2\right)
\]
by applying \(\det(1-B)\le e^{-\mathrm{tr} B}\) to
\(B=U^*D^*(1-K)DU\), and taking a square root. At each of the
left \(m\) boundaries use disjoint neighborhoods of size
\(\lfloor R/4\rfloor\). For a distance \(r\) up to that size there
are \(r\) cross-boundary spatial pairs, and for each an
upper-to-lower vertex matrix entry of magnitude \(\ge c/r\)
from the exact cross matrix. Summing squares gives \(c\log L\)
times \(|e^{it_h}-e^{it_{h-1}}|^2\) at each boundary, \(t_0=0\).
Fourier inversion and integration of successive phase differences
give the stated bound: each integral is \(O((\log L)^{-1/2})\).
In particular the probability all \(|C_h|\le1\) is at most
\((3C/\sqrt{\log L})^m\), with no dimension-dependent constant.

For a clean odd output \(D'\) in Majorana subset coordinates, let
\(N\) count the sites at which toggling its control could give
a balanced subset. Toggling at \(j\) flips both Majoranas
at earlier sites and \(A_j\) alone. Hence at two candidate sites
\(j<k\), the charge on \([j,k)\) in \(D'\) is in \(\{0,\pm1\}\):
it is half the difference of the signs of the two single toggles.
Only candidate neighbors contribute amplitudes to the coherent sum,
so \(H^c\le N/L\), by Cauchy--Schwarz with the exact signs retained.
Here the superscript \(c\) denotes the clean latent target law.
Under \(\mu_c=S^c/L\), one generates \(D'\) by drawing a true
clean label and toggling a uniform independent site \(J_0\).
On either strict side of \(J_0\) the original charge is either
the charge of \(D'\) or its negative.

On \(N\ge\epsilon L\) at least \(\epsilon L/3\) candidate sites
are on one strict side and at least \(R\) from the endpoints,
for large \(L\) with \(R=o(\epsilon L)\). Draw \(m+1\) uniform
sites independently of the word and \(J_0\). Conditional on this
event, the chance all such draws are separated by \(R\) within
that set is at least \((\epsilon/4)^{m+1}\) when
\(m R=o(\epsilon L)\), by discarding at most \(2R+1\) sites per
preceding draw. Conversely for every fixed separated tuple, that
event implies \(m\) consecutive original charges of magnitude
at most one, irrespective of \(J_0\). Averaging the joint
atom estimate rather than union bounding the possible positions gives
\[
 \mu_c(N\ge\epsilon L)
 \le (4/\epsilon)^{m+1}(3C/\sqrt{\log L})^m.
\]
Take \(m=\lceil\log L\rceil\) and
\(\epsilon=D_*/\sqrt{\log L}\) with large constant \(D_*\).
The bound is \(O(L^{-4}\sqrt{\log L})\).
The clean signal law \(\pi_c=4W^c/V_L\) is bounded by
\((L^2/V_L)\mu_c\), since \(H^c\le1\).
Consequently \(\E_{\pi_c}H^c\le\epsilon+O(L^{1/4}L^{-4}\sqrt{\log L})\).

Finally for the genuine target transition \(T(v|b)\), the
quadratic-over-linear inequality gives
\[
 \frac{W(x,v)^2}{S(x,v)}
 \le \sum_b T(v|b)\frac{W^c(x,b)^2}{S^c(x,b)}
\]
with vanished terms interpreted as zero. Sum over observed labels
and normalize by \(16/(LV_L)\) to obtain
\(\E_\pi H\le \E_{\pi_c}H^c\). In the range \(q\le CL^{-3}\) the
Fisher formula now gives \(O(1/(qL^3\sqrt{\log L}))+o(1)\).
Above it use further independent control flips and Fisher data
processing on \(q\le 1/2\). The parity achievability scale
\(O(L^{-13/4})\) is unchanged. Neither the sharp logarithm
nor the true full-record transition power is determined here.
\end{proof}

%% file: arc-escape.tex
\section{The actual arc amplitude ratio and the logarithmic endpoint}
\begin{theorem}
For the original two-copy Bell circuit at \(\beta=L^{-2}\),
the complete observed Fisher fraction tends to zero at
\(q=\kappa/(L^3\sqrt{\log L})\) for every fixed \(\kappa>0\),
including when the target labels are clean.
\end{theorem}
\begin{proof}
It is enough to give the observer clean target labels. In each odd
label \(y\), write \(v_j=(-1)^{b_j}\phi(x\oplus e_j,b)\),
\(a_j=|v_j|\), \(A_y=\sum_j a_j\). The actual \(v_j\ne0\)
have a common sign. To verify this, order the Majoranas
\(A_1,B_1,A_2,B_2,\ldots\). For a balanced subset \(D\) with
\(m\) of each type, its ordered product \(c_D\) has
\(\langle i^m c_D\rangle=|\det Q_{J,I}|\).
Indeed the grouped Wick Pfaffian is
\((-1)^{m(m-1)/2}i^m\det Q\); the sine-Cauchy determinant sign
is \((-1)^{m(m-1)/2+n_{AB}}\) where \(n_{AB}\) counts \(A\)
preceding \(B\), and reordering supplies \((-1)^{n_{BA}}\).
The true Pauli summands at \(j<k\) are related by multiplication
by \(Z_j Z_k=i^{k-j}c_E\), for the consecutive segment
\(E=[B_j,A_k]\). Balance forces the intersection with \(E\)
to have \(h\) of each type; the ordered product gains the sign
\((-1)^h\). Thus its phase changes from \(i^{m+k-j}\) to
\(i^{m+k-j-2h}\) exactly, without changing the real sign.

It follows that \(\pi(y)=A_y^2/V_L\) and
\(H_y=1/(L\sum p_j^2)\) with \(p_j=a_j/A_y\).
The positive pair law \(a_j a_k/V_L\) has marginal
\(\langle Z_jZ_k\rangle/V_L\) on sites, and conditional on
the cell the sites are independent draws from \(p\).
The finite critical correlation bound makes pairs of separation
less than \(\epsilon L\) in circular distance have total
limsup mass \(O(\epsilon^{3/4})\).

Let \(z_p\) be the interleaved roots of order \(2L\).
Set \(\chi_p=\tau_p(1_{p\in D}-1/2)\) with alternating types
\(\tau_p=\pm1\). The sine-Cauchy determinant magnitude is a
constant independent of \(D\) times
\(\prod_{p<q}|z_p-z_q|^{\chi_p\chi_q}\).
For the cancellation of its normalization, note that the
products of same- and opposite-type chords incident to a
point are \(L\) and \(2\), respectively, and use
\(\sum_p\chi_p\tau_p=2m-L\).
Complementing the balanced segment \(E\) negates its charges.
In the product of the two amplitudes, all cross-arc factors
cancel, leaving independent neutral charges on \(E,E^c\).
In each arc \(B\) of \(2n\) sites their occupation law at
half filling is proportional to
\[
 |\operatorname{Vandermonde}(z_J)|^2\prod_{j\in J}w_j,
 \qquad w_j=\prod_{i\in B,\ i\ne j}|z_i-z_j|^{-1}.
\]
The actual log ratio retains precisely the cross potential:
\(R=2\sum_{p\in E,q\in E^c}\chi_p\chi_q\log|z_p-z_q|\).

Write \(V_{jb}=\sqrt{w_j}z_j^b\), \(0\le b<n\).
The law is the projection on the columns of \(V\), with kernel \(K\).
If \(P_B=\prod_{j\in B}(z-z_j)\), the derivative \(P_B'(z_j)\)
has phase a common constant times \((-1)^j z_j^{n-1}\)
in the arc order. Lagrange interpolation gives
\(\sum_j z_j^m/P_B'(z_j)=0\), \(0\le m\le2n-2\).
Thus conjugation by the alternating sign diagonal maps \(K\)
to \(1-K\). Its same-parity diagonal blocks are \(I/2\).
The opposite blocks are half a unitary graph matrix
\(V_{\rm odd}V_{\rm even}^{-1}\).
Lagrange interpolation on the even nodes gives squared
off-diagonal entries
\[
 4|K_{oe}|^2=\frac{|P_{\rm even}(z_o)|}{|P'_{\rm odd}(z_o)|}
    \frac{|P_{\rm odd}(z_e)|}{|P'_{\rm even}(z_e)|}
    |z_o-z_e|^{-2}.
\]
For \(e=2a,o=2b+1\), the two product ratios are
\(2\sin((n-a-1/2)\pi/L)R_aR_{n-1-a}\) and
\(2\sin((b+1/2)\pi/L)R_bR_{n-1-b}\), where
\(R_m=\prod_{s=1}^m\sin((s-1/2)\pi/L)/\sin(s\pi/L)\).
On macroscopic complementary arcs \(R_m\asymp_\epsilon (m+1)^{-1/2}\):
factor off the arguments (the Wallis ratio), then sum the bounded
logarithmic derivative of \(\sin x/x\) away from its far zero.
In particular \(|K_{oe}|^2\asymp_\epsilon
\sqrt{(n-a)(b+1)/((a+1)(n-b))}/(2b+1-2a)^2\).

We record the phase-localization argument. For a projection \(K\)
and real \(u_j\), the determinant modulus of
\(\E e^{it\sum\chi_j u_j}\) is at most
\(\exp(-\mathcal D/4)\), with
\(\mathcal D=\sum_{i,j}|K_{ij}|^2|e^{it u_i}-e^{it u_j}|^2\),
as above. The variance of a linear form is
\(\tfrac12\sum |K_{ij}|^2(u_i-u_j)^2\).
On dyadic endpoint shells of size \(s\) this variance is bounded
by the sum of \(\|u\|_\infty^2+s^2\|u'\|_\infty^2\), using
enlarged shells for the derivative. In fact comparable adjoining
shells use the Lipschitz numerator against the inverse square;
separated same-side shells of sizes \(s<S\) have total squared
kernel weight \(O(\sqrt{s/S})\); opposing nonadjacent shells
have weight \(O(\sqrt{sS}/L)\). Both matrices have bounded
dyadic row sums. For bounded functions \(F,G\) on disjoint
site sets, negative association \cite{lyonsNA} gives
\(|\operatorname{Cov}(F,G)|\le
 \sum_{i,j}\operatorname{osc}_i(F)\operatorname{osc}_j(G)|K_{ij}|^2\).
To see this, add and subtract each function from the corresponding
increasing linear sum of its coordinate oscillations, then add
the two matching-sign covariance bounds and the two opposite-sign
bounds.

Condition on the complementary charges, writing
\(f(p)=2\sum_q\chi_q\log|z_p-z_q|\).
Measure \(p,q\) from a common endpoint gap. At scales
\(r=16^m\in[L^{1/10},L^{1/3}]\), take \(p_1,p_2,p_3\)
in small fixed neighborhoods of \(r,2r,3r\);
require opposite parity for the first edge and choose \(p_4\)
as the closest site of parity opposite to \(p_3\) to \(p_2p_3/p_1\).
Use the contrast \(X=f(p_1)-f(p_2)-f(p_3)+f(p_4)\).
Its coefficient \(g(q)\) is twice the logarithm of the corresponding
cross ratio of four actual chords. Near the endpoint
\(|g|\lesssim q/r+1/r+(r/L)^2\), \(|g'|\lesssim1/r\),
by the multiplicative matching and the sine expansion.
Until the complementary arc midpoint its far bounds are
\(O(r/q),O(r/q^2)\); in the other half they are
\(O(r/L),O(r/L^2)\) by macroscopic separation of the other end.
The shell variance bound therefore makes a smooth cutoff to
\([r/(2a),2ar]\), equal to one on \([r/a,ar]\), cost
\(O(a^{-2})+o(1)\) in mean square for fixed \(a\).

For each fixed \(t\ne0\), the function
\(2\log[(1+x)(6+x)/((2+x)(3+x))]\) has nonconstant wrapped
phase \(e^{it(\cdot)}\) on positive \(x\).
Two fixed \(q/r\) intervals therefore give a positive phase
separation, uniformly for sufficiently small triple neighborhoods.
The actual complementary kernel gives a fixed positive
\(\mathcal D\) from opposite-parity pairs in these intervals.
Thus the triple-average \(Y_r\) of \(|e^{itX}-1|^2\)
has expectation bounded below by a fixed \(c_t>0\).
Its cutoff version has \(L^1\) error \(O_t(1/a)+o(1)\);
the cut versions' average over the \(\asymp\log L\) scales has
variance \(o(1)\) by the disjoint-set covariance bound
(and a bounded number of overlapping neighbors for fixed \(a\)).
Chebyshev, then Markov for the cutoff error and \(a\to\infty\)
after \(L\to\infty\), show that the uncut average is bounded
below in probability, uniformly over the macroscopic pairs.

The triangle inequality bounds each contrast phase defect
by twice the sum for its two actual edges. In the triple
average each edge has weight \(O(r^{-2})\): for the rounded
second edge, fixing \(p_1,p_3\) leaves at most a constant
number of \(p_2\)'s for a given \(p_4\).
The first arc's kernel is bounded below by \(c/r^2\) on these
edges, and its edge sets are disjoint across scales.
Therefore the conditional \(\mathcal D\) for \(R\) diverges in
probability for every \(t\ne0\). Gaussian Fourier smoothing
and dominated convergence give \(\Pr(|R|\le M)\to0\) for
each fixed finite \(M\), uniformly for macroscopic pairs.
Remove the pair cutoff using the critical correlation bound.

Finally the preceding rare-candidate estimate implies
\(N\le C L/\sqrt{\log L}\) outside a negligible signal set.
On \(\sqrt{\log L}H\ge\eta\) one has
\(N\sum_jp_j^2\le C/\eta\), so at least half of the conditional
site mass lies in \([1/(4N),4C/(\eta N)]\) for \(p_j\):
the lower tail costs at most \(1/4\) by counting and the
upper tail at most \(1/4\) by the second moment.
Two conditionally independent draws from this band have
bounded log ratio with probability at least \(1/4\).
Escape therefore gives \(\sqrt{\log L}H\to0\) in signal
probability. The actual full-record Fisher formula from the
preceding sections yields the endpoint limit. Data processing
extends collapse to noisy targets. No sharper threshold is claimed.
\end{proof}

%% file: extension.tex
\section{Quantitative escape of a growing amplitude window}
Let \(m=\log L\). In the same experiment, the complete Fisher
fraction vanishes even at
\(q=L^{-3} m^{-1/2}\exp(-m^{1/32}/2)\).
We quantify the preceding conditional determinant proof.
Retain pairs whose circular separation is at least
\(\lambda L\), \(\lambda=m^{-1/64}\), losing
\(O(m^{-3/256})\) in the physical pair law.
The arc Wallis products cost at most \(C/\lambda\) in
their prefactors: after factoring the linear arguments, the
increments of \(\log(\sin x/x)\) sum to at most
\(\log(C/\lambda)\) by monotonicity. Thus the squared kernel
shell upper bounds incur at most \(\lambda^{-4}\), and
the lower bound on the same-scale opposite-parity edges
is \(c\lambda^2/r^2\).

Use the same four-point contrasts on the \(J\asymp m\)
scales with localization parameter \(a=m^{1/12}\).
At the remote end the coefficient and derivative bounds are
now \(O(r/(\lambda L))\) and \(O(r/(\lambda^2 L^2))\);
these are still power-small. The averaged squared cutoff error
has expectation \(O(\lambda^{-4}a^{-2})+O(L^{-c})\);
Markov makes its probability of exceeding \(c_0\lambda^2\)
at most \(O(m^{-7/96})\), for any fixed \(c_0>0\).
Uniformly for \(0<|t|\le t_0\) with \(t_0\) small fixed,
the two separated local coefficient intervals have wrapped
defect at least \(ct^2\). Thus the complementary determinant
gives expected truncated averaged phase defect at least
\(c\lambda^2t^2\). Two scales with ratio \(s/r\ge8a^2\)
now have cross-kernel sum at most
\(C\lambda^{-4}a^5\sqrt{r/s}\), by separation at least \(s/(4a)\)
and their actual supports. Negative association bounds the
same covariance as before; overlapping neighbors are only
\(O(\log a)\). The variance of the truncated mean is therefore
\(O((1+\log a+\lambda^{-4}a^5)/m)\).
For \(|t|\ge m^{-1/16}\), Chebyshev failure at threshold a
small multiple of \(\lambda^2t^2\) is \(O(m^{-5/24})\).
The square-root comparison of averaged phase energies costs
at most \(|t|\) times the root-mean-square cutoff error,
so outside those two rare events the genuine mean defect
is at least \(c\lambda^2t^2\).

The actual two edges per contrast thus contribute conditional
determinant energy at least \(cm\lambda^4t^2\).
For \(m^{-1/16}\le |t|\le t_0\) the expected determinant
modulus is at most \(C m^{-7/96}+e^{-c m^{13/16}}\).
Gaussian smoothing with width \(M=m^{1/32}\) costs
\(O(Mm^{-1/16})\) below this frequency range and
\(O(e^{-cM^2})\) above. Restoring the physical pair cutoff
gives \(Q_L(M)=O(m^{-3/256})\) for the true log-ratio window.

In a signal cell with \(N\) candidate sites at least half
the conditional site mass lies between \(1/(4N)\) and
\(4\sum_jp_j^2\); two independent draws from this law
therefore have comparable log ratio up to
\(\log(16N\sum p_j^2)\) with probability at least \(1/4\).
On the true signal law the earlier tail gives
\(N\le C L/\sqrt m\) except on a negligible event, hence
\(\pi(H\ge16C m^{-1/2}e^{-M})=O(m^{-3/256})+o(1)\).
Splitting the bounded Fisher integrand at this threshold
gives at the stated \(q\) an error at most \(O(e^{-M/2})\)
plus the rare-event mass and the inherited \(o(1)\).
Data processing covers noisy targets. This proves a
one-sided converse, not a sharp transition or an optimal
stretched-log power.

%% file: syndrome.tex
\section{Nonlinear calibration syndromes for control-label faults}
Checking known symmetries in measurement data is an established idea~\cite{symver}; our quantitative separation concerns the actual physical Bell distribution and the stated fixed affine syndromes. The Fisher problem at the operating bias and the problem of
detecting corrupted Bell records on a calibration preparation
are different. We use the actual balanced Majorana support of
Section 11 to decide whether an exact or low-false-rejection
linear syndrome suffices to detect a correlated control mask.
The target labels are clean and observed. The latent label is
drawn from the same two-copy physical preparation. A fixed
unknown classical control-bit mask $u\in\mathbb F_2^L$ is then
applied; random masks independent of the ideal record are also
allowed. No extra probe or quantum control is introduced.

\begin{theorem}[Balance test versus linear syndromes]
\label{syndromethm}
At zero rotation, let the nonlinear test reject precisely
when the two Majorana subsets have unequal cardinalities.
Its false-rejection probability is zero. Every odd-weight
control mask is detected with probability one. For every
nonzero even-weight mask of weight $w$, its probability
of passing the test is at most
\[
 b(w/\pi^2),\qquad
 b(v)=\frac1{2\pi}\int_{-\pi}^{\pi}
                    e^{-2v\sin^2(t/2)}dt .
\]
In particular the detection probability is bounded below by
a universal positive constant and tends to one as $w\to\infty$.
For a mask uniform on a control subspace of dimension $r$,
the pass probability is at most $C/\sqrt r+e^{-cr}$.
In contrast, a deterministic linear syndrome accepting a
fixed vector of affine parity checks has either at least
a universal positive false-rejection probability on the
clean preparation, or detects no even control mask at all.
This last exclusion also holds asymptotically for randomized
linear syndromes with vanishing clean false rejection.

All these conclusions hold up to an additive $o(1)$ at the
original known operating offset $\beta=L^{-2}$ (except that
the exact clean-zero statements become approximate).
The test uses labelled control and target bits and linear
classical work. It is a fault-detection theorem, not a recovery
map or a new Fisher threshold.
\end{theorem}
\begin{proof}
In the Majorana subset description the clean support is precisely
$\mathcal B=\{(I,J): |I|=|J|\}$. Every balanced subset has
nonzero amplitude because the sine-Cauchy minors in Section 11
are nonzero. The clean probabilities are the projection
determinantal law on occupation sets $(I^c,J)$ with kernel
\[
 K=\frac12\begin{pmatrix}1&Q^{\mathsf T}\\Q&1\end{pmatrix}.
\]
Here $1$ denotes the identity matrix, and the cross matrix has
entries $Q_{ji}=1/[L\sin(\pi(i-j-1/2)/L)]$ in the conventions
of the original Majorana result. In particular both adjacent
opposite-type entries around the interleaved cycle
$A_1,B_1,A_2,B_2,\ldots,A_L,B_L$ have magnitude in $K$ at
least $1/\pi$ (including the seam, up to sign).

Let $S$ be the subset of Majorana bits toggled by any additive
label translation. Write $S_A,S_B$ for its type subsets and
$N_S$ for the number of occupied determinantal vertices in $S$.
For an originally balanced label the translated balance condition
is exactly
\[
 |S_A|-|S_B|-2(|I\cap S_A|-|J\cap S_B|)=0
 \quad\Longleftrightarrow\quad 2N_S=|S|.
\]
This relates the observed support test to the actual projection
law, not a uniform distribution on hypothetical logical words.
By Cauchy--Binet the generating function for $N_S$ is
$\det(1+(z-1)K_S)$, where $K_S$ is the principal restriction.
It is the generating function of independent Bernoulli variables
with parameters the eigenvalues of $K_S$. No independence of
the physical site variables is inferred.
Their sum of variances is
\[
 v_S=\operatorname{tr}(K_S-K_S^2)
          =\sum_{i\in S,\ j\notin S}|K_{ij}|^2 .
\]
Taking just the nearest interleaved cycle edges gives
$v_S\ge |\partial S|/\pi^2$, where $\partial S$ is the set
of cycle edges crossing $S$. For any proper nonempty $S$,
$|\partial S|\ge2$.
The count characteristic function has modulus bounded by
$\exp[-2v_S\sin^2(t/2)]$, because
$|1-p+pe^{it}|^2=1-4p(1-p)\sin^2(t/2)$.
Fourier inversion bounds every count atom by $b(v_S)$.
This function is strictly below one at positive argument
and is at most $C/\sqrt v$ for $v>0$ by the lower bound
on $|\sin(t/2)|$ in $[-\pi,\pi]$.

A control-bit toggle at site $j$ multiplies the Pauli label by
$Z_j$ up to its irrelevant sign, so in Majorana subset coordinates
it toggles both types at sites $i<j$ and only $A_j$.
For a mask $u$ define suffix parity $c_i=\sum_{j\ge i}u_j$
in $\mathbb F_2$, with $c_{L+1}=0$.
Its toggled indicators on $A_i,B_i$ are exactly
$c_i,c_{i+1}$. Thus $|S|$ has parity equal to the mask weight
$w$ and the cycle boundary count is $w+(w\bmod2)$.
Odd $w$ cannot pass the balance equation and even nonzero $w$
gives the advertised bound. A uniform mask from an
$r$-dimensional linear subspace has $r$ pivot coordinates
independent fair bits; hence $w\ge r/4$ except with probability
$e^{-cr}$ by Hoeffding. Averaging the bound yields the
stated high-rank noise result, which depends on the uniform
law and not merely the rank of the noise support.
It also shows that randomizing the clean law over such a control
subspace moves it far in total variation: the randomized law
assigns at most $C/\sqrt r+e^{-cr}$ mass to $\mathcal B$,
where the original law assigns one.

For linear tests, an affine Majorana parity on a nonempty
proper subset $S$ equals $N_S\bmod2$ up to a fixed bit.
At $t=\pi$ the characteristic bound just proved gives
\[
 |\mathbb E(-1)^{N_S}|\le e^{-2v_S}\le e^{-4/\pi^2}.
\]
Thus either value has probability at least
$c_*=(1-e^{-4/\pi^2})/2>0$.
If an affine linear syndrome has even one such row,
accepting a fixed syndrome value incurs false rejection
at least $c_*$. Conversely if all rows are supported on the
empty or full Majorana subset, the only nonconstant row is
total subset parity, which is identically zero on
$\mathcal B$ and unchanged by every even control mask.
Rows outside that class cannot be present in a deterministic
syndrome with false rejection below $c_*$. For random syndrome
selection independent of the record, the chance of selecting
at least one such row is at most the average false rejection
divided by $c_*$. Hence vanishing false rejection forces
vanishing detection for even masks. This conclusion refers to
accepting one prescribed affine syndrome, not a nonlinear
function of a multi-bit linear readout: the latter includes
the balance test itself if the complete label is read.

Finally the trace distance of the clean two-copy preparation
at $\beta$ from its zero-angle value is at most
$|\beta|\|M\psi\|/2=|\beta|\sqrt{V_L}/2=O(L^{-9/8})$,
by integrating the unitary rotation on the initial state.
A fixed label translation and subsequent classical tests
cannot increase this distance. Replacing the zero-angle
preparation therefore changes each probability uniformly
by $o(1)$ at $\beta=L^{-2}$. The randomized argument uses
$c_*-o(1)>0$ in place of $c_*$. The subset conversion is a
known suffix-parity transformation from the Bell bits
followed by integer counts and comparison, taking linear
classical work.
\end{proof}
This example is a nonlinearity separation for the actual
physical noise model. It does not embed a designed arbitrary
latent alphabet into the Ising chain: in fact the exact
translation stabilizer of the balanced support consists only
of the empty and full Majorana subsets. To verify this
independently, an invariant translation must take the empty
subset to a balanced subset; applying it to every balanced
singleton pair forces the membership of every $A_i$ and
every $B_j$ in the translating subset to agree. Therefore
there is no high-dimensional exact translation-invariant
logical prior on the full clean Bell-label support.
The nonlinear test detects faults but cannot by itself identify
the original label, nor distinguish an odd fault from a genuine
small-angle signal. No claim with corrupted target labels,
outcome-dependent fault masks or a modified physical circuit
is made. The earlier Fisher crossover bounds remain unchanged.

%% file: static-mask.tex
\section{Sharp identification of a persistent control mask}
In the previous section the nonlinear syndrome asks whether a record has been corrupted, not which mask caused the corruption. There is a different operational question when the same unknown inversion persists across independent full Bell calibration shots. In that case a subsequent record can be corrected by subtracting an identified mask. The assumption of persistence is essential: no such conclusion follows for independent random faults varying from shot to shot.

\begin{theorem}[Static control-mask calibration]\label{staticmask}
In the zero-angle calibration experiment of the previous section, suppose the same arbitrary \(u\in\mathbb F_2^L\) is added to the control labels on each shot, and all target labels are observed without corruption. For every fixed desired worst-case block error \(\alpha\in(0,1/2)\), the necessary and sufficient number of independent full Bell calibration shots to recover \emph{every bit} of \(u\) is
\[
                         \Theta_\alpha(\log L).
\]
A sufficient number at zero angle is \(C(\log L+\log(1/\alpha))\); the decoder takes linear work per shot and imposes no independence of simultaneous site outcomes. The converse permits an arbitrary estimator of the full labeled records and continues to hold when the mask is restricted to a known subspace of disjoint adjacent even masks. For the original known small bias \(\beta=L^{-2}\), the same sharp order holds for every fixed \(\alpha\). Neither hypothesis allows additional calibration preparations or modified measurements. This result does not identify shot-dependent control errors or change the earlier Fisher crossover.
\end{theorem}

\paragraph{Upper bound: use a signed local correlation.}
Use the known Majorana conversion of each observed Bell record, and let \(s_{A_i}=(-1)^{n_{A_i}}\), \(s_{B_i}=(-1)^{n_{B_i}}\) denote occupation parities in the determinantal coordinates of the previous section. On the uncorrupted preparation the projection kernel has \(K_{A_i,A_i}=K_{B_i,B_i}=1/2\), so the two-point determinant gives
\[
 \mathbb E(s_{A_i}s_{B_i})=-4|K_{A_i,B_i}|^2\le-4/\pi^2 .
\]
The control mask toggles these coordinates by \(c_i,c_{i+1}\), respectively, in the suffix notation of the previous section; their product therefore changes by \((-1)^{u_i}\). The empirical sign of \(-s_{A_i}s_{B_i}\) estimates this bit from independent shots with a constant nonzero mean magnitude. Hoeffding's inequality gives individual error at most \(e^{-cm}\) after \(m\) shots. A union bound over the \(L\) bits proves sufficiency and does not suppose independent pixels within a shot. The full conversion, accumulation and final sign decoder are linear per record.

\paragraph{The physical determinantal law as a discrete circular ensemble.}
The converse requires the actual probabilities rather than only the balance constraint. Interleave \(A_i,B_i\) at residues \(2i-2,2i-1\) on a circle of \(M=2L\) vertices. Put \(z_r=e^{2\pi i r/M}\) and
\[
 F_{rk}=M^{-1/2}z_r^k,\qquad 0\le k<L .
\]
The projection \(FF^\dagger\) is diagonally gauge-equivalent to \(K\) of the previous section. Indeed, its entry at difference \(d\ne0\pmod M\) is
\[
 e^{\pi i(L-1)d/M}\,\frac{\sin(\pi d/2)}{M\sin(\pi d/M)} .
\]
Same-type offdiagonal entries vanish; for \(r=2i-2,s=2j-1\) the real numerator has sign \((-1)^{i-j+1}\), removed by choosing gauge \(D_r=e^{\pi i(L-1)r/M}(-1)^i\) on \(A_i\) and \(D_s=e^{\pi i(L-1)s/M}(-1)^{j+1}\) on \(B_j\). The diagonals agree. Consequently the probability of any size-\(L\) occupied set \(X\) is exactly
\[
 P(X)=|\det F_{X,:}|^2
     =M^{-L}\prod_{\{a,b\}\subset X}|z_a-z_b|^2 . \tag{S1}\label{static_vandermonde}
\]
This is the finite Fourier projection law obtained from the physical state; the gauge is only a calculation of its minors. We do not replace it by a continuous random matrix distribution. The standard determinantal identities used below follow from the same projection law~\cite{lyonsNA}.

\paragraph{A prior of isolated even masks.}
For an index \(j\in\{2,\ldots,L\}\), toggling the two consecutive control bits \(j-1,j\) toggles exactly the adjacent Majorana vertices \(S_j=\{B_{j-1},A_j\}=\{2j-3,2j-2\}\), by the suffix formula. Choose a set \(J_*\) of indices with spacing \(\lceil\sqrt L\rceil\), within an interval of length at most \(L/2\), so \(n=|J_*|\asymp\sqrt L\) and the pairs are widely separated around the circle. Give the estimator even the knowledge that the unknown control mask is a sum of these disjoint two-bit vectors with independent fair coefficients \(b_j\). This is a prior on a known subset of the permitted static masks. The corrupted records are the clean occupied sets translated by the same union of pairs selected by the \(b_j\)'s.

Let \(E_j\) be the event that in every one of the \(m\) shots, the pair \(S_j\) has precisely one occupied point before corruption. It is a deterministic property also of the reported record: toggling both vertices preserves whether the occupation count is one. The per-shot probability is
\(p_L=1/2+2|K_{2j-3,2j-2}|^2\), bounded away from zero and one, uniformly in large \(L\). Independence of shots gives \(\Pr(E_j)=p_L^m\).

We may reveal the true coefficients \(b_j\) of \emph{all} pairs for which \(E_j\) fails, without making the estimation problem harder. The remaining coefficients are not revealed. In particular all remaining candidate translations independently swap adjacent occupied/empty vertices on every shot, and every candidate still lies on the exact support in \eqref{static_vandermonde}, with positive probability. The result will bound recovery even in this enriched experiment, not just the number of masks passing a feasibility check.

\paragraph{Many unresolved pairs.}
Write \(A=\sum_{j\in J_*}\mathbf1_{E_j}\) and \(\mu=n p_L^m\). For two separated vertex pairs \(S_j,S_k\) the single-shot covariance of the indicators of exactly one occupied vertex is \(O(d^{-2})\), where \(d\) is their cyclic distance. To see this, use \(n_a+n_b-2n_an_b\) for a pair and expand the product. Each joint occupation moment is the determinant on at most four vertices. Subtracting the product of pair moments removes permutations internal to each block; every remaining permutation contains at least two cross-block kernel entries. Each entry is \(O(1/d)\) from the displayed Fourier formula and all other entries are bounded by one. This proves the covariance bound without an independence approximation. Our chosen separation is at least \(c\sqrt L\), so for all \(j\ne k\),
\[
 \Pr(E_j\cap E_k)\le(p_L^2+C/L)^m,\qquad
 \frac{\operatorname{Var}(A)}{\mu^2}
   \le\frac1{\mu}+(1+C'/L)^m-1 .
\]
For \(1\le m\le c_0\log L\) and small enough absolute \(c_0>0\), \(\mu\to\infty\) polynomially and the relative variance tends to zero. Thus with probability tending to one at least \(\mu/2\) distinct coefficients remain unrevealed.

\paragraph{Bounding all posterior single-bit odds.}
For any adjacent pair \(S_j=\{a,a+1\}\), away from its two vertices define
\[
 f_j(r)=\log\frac{|z_{a+1}-z_r|}{|z_a-z_r|},\qquad
 f_j(a)=f_j(a+1)=0,\qquad G_j(X)=\sum_{r\in X} f_j(r).
\]
When the pair is singly occupied, its swap changes the log likelihood \eqref{static_vandermonde} by \(2G_j(X)\) or its negative depending on which point was occupied. This treats the other occupied vertices exactly.

Reflection exchanging the two neighboring vertices shows \(\sum_r f_j(r)=0\). Moreover
\[
 |f_j(r)|\le\frac{C}{1+\operatorname{dist}(r,S_j)},\qquad
 \sum_r f_j(r)^2\le C .
\]
For the first inequality use the first derivative \((\pi/M)\cot(\pi t/M)\) of \(\log|2\sin(\pi t/M)|\) along the unit shift; the cyclic distance from any other integer vertex to the interval is at least one. Summing squared bounds on the circle gives the second. Since \(K_{rr}=1/2\), \(\mathbb E G_j=0\). The DPP linear-statistic identity yields
\(\operatorname{Var}(G_j)=\operatorname{tr}(K f_j^2)-\operatorname{tr}(K f_j K f_j)\le \frac12\sum_r f_j(r)^2\le C\);
the subtracted term is nonnegative as the trace of the square of \(K f_j K\) for this projection. It follows that the conditional first absolute moment of \(G_j\), given that its pair is singly occupied, is bounded by a constant independent of \(L\), since the conditioning has probability at least a positive constant.

For the true clean shots \(X_t\) call a pair good if \(E_j\) holds and \(\sum_{t=1}^m|G_j(X_t)|\le C_1 m\). The expected count of unresolved but not good pairs is at most \((C/C_1)\mu\): condition on \(E_j\), under which the independent shot laws are the conditional one-shot laws, and apply Markov's inequality. Choose the fixed \(C_1\) large enough. With probability at least \(0.9-o(1)\) the number of good pairs is at least \(\mu/4\), using the count concentration and another Markov bound.

For every such pair, the log-likelihood ratio remains uniformly bounded by \(C_2m\) in absolute value for \emph{every} possible assignment of the other unrevealed coefficients, not merely at the true clean record. To verify this, each other unresolved pair changes \(G_j\) by at most \(|f_j(a_k+1)-f_j(a_k)|\le C/d(j,k)^2\). This mixed second difference follows from the second derivative of \(\log|2\sin(\pi t/M)|\), bounded in magnitude by \(C/d^2\) at separation \(d\). The sum over the separated pairs is bounded by a universal constant (even a full set of separated integer pairs has a summable inverse-square bound). The total change across all shots is therefore at most \(Cm\). Changing the bit at \(S_j\) itself leaves its field unchanged. This proves the uniform likelihood-ratio claim without assuming that its orientation or its field is independent of the rest of the system.

The prior is uniform and the auxiliary revealed-index set is determined from the reported records. For every observed transcript augmented by the revealed true coefficients, the posterior on the remaining bits is proportional to the product of the genuine configuration probabilities. For each of the good pairs just found, the conditional probability of either bit value given \emph{all} other unrevealed bits is at least \(\eta_m=(1+e^{C_2m})^{-1}\). The same holds given any subset of the remaining bits by averaging. Therefore if there exist \(k\) such bits for a transcript, the largest posterior mass of any entire assignment is at most \((1-\eta_m)^k\) by the chain rule. The property of having these uniform odds bounds is a property of the augmented transcript, even though we established its prevalence using the true clean shots.

Using \(k\ge\mu/4\) with probability at least \(0.9-o(1)\), the Bayes optimal probability of identifying the entire mask is at most
\[
 0.1+o(1)+\exp(-\mu\eta_m/4).
\]
By reducing \(c_0\) if necessary, \(\mu\eta_m\to\infty\) for \(m\le c_0\log L\); this follows from \(n\asymp\sqrt L\), a fixed lower bound on \(p_L\), and \(\eta_m\ge \tfrac12e^{-C_2m}\). This bounds the Bayes success probability by \(0.1+o(1)\), even with the extra true-mask revelations. The zero-shot case is immediate from the prior. In particular no estimator of the unaugmented full record can have worst-case block error below \(1/2\) in that sample regime. This proves the necessary logarithmic order.

\paragraph{Bias and interpretation.}
The earlier trace-distance estimate \(O(L^{-9/8})\) for the clean preparation at known \(\beta=L^{-2}\) is uniform under additive masks. Across \(O(\log L)\) independent calibration shots the transcript distance is \(o(1)\), by product telescoping and measurement contraction. Thus the same fixed-error upper and lower bounds transfer at the working offset; for small \(\alpha\) choose a slightly smaller fixed zero-angle error in the upper bound before the transfer. The estimator may then invert the recovered mask on future readouts only while this same deterministic inversion persists. It does not decode an independently varying correlated fault, require a designed logical input, recover the unobserved ideal labels under target faults, or establish a new stochastic Fisher threshold. Prior symmetry verification detects errors using support rules~\cite{symver}; the present matching identification theorem instead exploits the likelihood of the physical projection distribution and its bounded adjacent-swap fields.